\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,textwidth=158mm,textheight=242mm,centering,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[unicode,hidelinks,pdfauthor={Mark Gladden - Astra 6.3},
 pdftitle={Persistent spectra for doubling and tripling on one input},
 pdfsubject={Dynamical systems and ergodic theory},
 pdfkeywords={doubling and tripling, lacunary trigonometric sums, ergodic averages, generic points, Hausdorff dimension, packing dimension, weighted pressure, Furstenberg slicing}]{hyperref}
\pdftrailerid{}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{hatwide}{005E}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\dim_{\rm H}}
\newcommand{\PP}{\dim_{\rm P}}
\newcommand{\EE}{\mathbb E}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathbf 1}
\newcommand{\ha}{D_{\rm Haar}}
\newcommand{\one}{D_{\rm one}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\DeclareMathOperator{\Ent}{H}

\title{\bfseries Persistent spectra for doubling and tripling\\ on one input}
\author{Mark Gladden - Astra 6.3\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We study the empirical law of $(2^j x,3^j x)$ modulo one and the set where the averages of $\cos(2\pi(2^j+3^j)x)$ converge to $y$. For a prescribed ergodic joint law, the Hausdorff and packing dimensions of its generic set both equal the positive part of the conditional ternary entropy in base three minus the binary entropy deficit in base two. A uniform digit estimate at the translation fixed by the past also permits changes of law with scale. For the cosine level sets, distinct invariant optimizations give the two dimensions near zero. They also hold for $0\le y\le .78$ if in every empirical limit almost every ergodic component has mean at most $.78$, with the reflected test for negative targets. With this restriction, convergence of the slow empirical law reduces packing dimension to the Hausdorff value. Without component restrictions, Hausdorff dimension is strictly smaller than packing dimension for $0<|y|\le .671$. A corner of the positive diagonal pressure governs the count at one deadline for $2/3\le y\le 3/4$. On this interval the counting exponent exceeds persistent packing dimension by more than $.000413$. We compute bounds that relax compatibility across scales and give an arithmetic constraint on alignments. At $.70$ the unrestricted dimension intervals still overlap.
\end{abstract}

\section{One parameter and two resolutions}\label{intro}
Write $\T=\R/\Z$, with probability Haar measure. We consider
\[
 T(u,v)=(2u,3v),\qquad g(u,v)=\cos(2\pi(u+v)),\qquad
 S_n g=\sum_{j=0}^{n-1} g\circ T^j.
\]
Take the input $x$ in one period $[0,1)$, with the endpoints identified. On the diagonal put
\[
 L_n(x)=\frac1n\sum_{j<n}\delta_{T^j(x,x)},\qquad
 E_y=\{x:L_n(x)g\longrightarrow y\},\qquad
 G_\mu=\{x:L_n(x)\longrightarrow\mu\}.
\]
Here and below $\nu g=\int g\,\dd\nu$, limits of measures are weak, and sums start at zero. Fan \cite[\S6.7]{Fan} asks about pressure for the real and imaginary parts of characters with frequencies $a2^j+b3^j$. We obtain the pressure on the positive cosine ray for $a=b=1$ and show that differentiability fails there. Starting at $j=1$ instead changes the sums by at most two. Counting intervals which attain a value at time $n$ allows a new choice of the input for each $n$. Persistence asks what the same input can sustain through all sufficiently large times.

All logarithms are natural. Put
\[
 P=\log 2,\quad Q=\log 3,\quad r=P/Q,\quad K=[2/3,3/4].
\]
Unless specified otherwise, laws on the torus are $T$-invariant probabilities. Denote the slow projection by $\pi$, write $h=h_\mu(T)$, $h_u=h_{\pi\mu}(\times 2)$, and put
\[
 z=\mu g,\qquad f=h-h_u,\qquad d=P-h_u,\qquad F=f/Q,\qquad b=d/P.
\]
The functions $F,b$ take values in $[0,1]$. For $-1\le y\le 1$ define
\begin{equation}\label{stars}
 H_*(y)=\max_{z=y}(F-b),\qquad D_*(y)=\max_{z=y}(F-rb).
\end{equation}
These are signed variational values. Let $\ha(y)$ denote the maximum of $F$ at mean $y$ with $\pi\mu$ Haar, when feasible. Dimensions of the empty set are zero and $a_+=\max(a,0)$.

\begin{theorem}[Prescribed statistics]\label{mainlaw}
For an ergodic law $\mu$,
\[
 \HH G_\mu=\PP G_\mu=(F(\mu)-b(\mu))_+ .
\]
For any invariant law, positive $F-b$ gives the lower bound $F-b$ for both dimensions. We leave the matching upper bound for general nonergodic prescriptions open. If $F=b$, generic points exist in every open interval. When $F<b$ the ergodic dimension formula makes no assertion of existence.
\end{theorem}

For example, take independent digit pairs over time, with binary probabilities $.9,.1$. Conditional on the binary digit, choose the ternary digit uniformly from $\{0,1\}$ or $\{1,2\}$, respectively. Both dimensions are
\[
 \frac{\log 2}{\log 3}+\frac{-.9\log .9-.1\log .1}{\log 2}-1.
\]
The construction allows forbidden pairs in the limiting law. It allows a small fraction of errors in finite words.

For a law $\nu$ write $\mathcal E_\nu$ for its ergodic decomposition, a probability on ergodic laws. For $y\ge0$ let $E_y(Z,\alpha)$ consist of those points of $E_y$ for which
\begin{equation}\label{cutoff}
 \mathcal E_\nu\{\rho:z(\rho)>Z\}\le\alpha
 \qquad\text{for every limit point $\nu$ of $(L_n(x))$.}
\end{equation}
Let $E_y^{=}$ be the subset of $E_y$ requiring $z(\rho)=y$ almost surely in each such decomposition. For a negative target reflect the tests by replacing $z$ by $-z$ and the target in the tests by $|y|$.

\begin{theorem}[Component restrictions]\label{maincap}
For $|y|\le .78$ use $Z=.78$. For $|y|\in K$ one may instead use $Z=.81$. Then
\[
 \begin{array}{c|cc}
 \text{set}&\HH&\PP\\ \midrule
 E_y^{=}\ \text{or}\ E_y(Z,0)& H_*(y)&D_*(y)\\
 \text{either set with }\pi L_n(x)\text{ convergent}& H_*(y)&H_*(y)
 \end{array}
\]
The limiting slow law in the second row can depend on $x$. For $|y|\in K$ and $0\le\alpha\le1$,
\begin{align*}
 H_*(y)&\le\HH E_y(.81,\alpha)\le H_*(y)+.49\alpha,\\
 D_*(y)&\le\PP E_y(.81,\alpha)\le D_*(y)+.49\alpha .
\end{align*}
For $0<|y|\le .78$ one has
\[
 \ha(y)<H_*(y)
 =\max_{\substack{\mu\ {\rm ergodic}\\ z(\mu)=y}}\PP G_\mu
 <D_*(y).
\] On $K$ even a single common non-Haar slow law gives a strict uniform improvement over $\ha$.
\end{theorem}

To state the unrestricted ranges put
\begin{align}
 a_n(s,u)&=\log\int_{\T}\exp(sS_ng(u,v))\,\dd v,\qquad
 B(s)=\lim_n n^{-1}a_n(s,0),\notag\\
 A(s)&=\lim_n\frac1n\log\int_\T e^{a_n(s,u)}\,\dd u,\qquad
 R(s)=\lim_n\frac1{rn}\log\int_\T e^{r a_n(s,u)}\,\dd u .\label{functions}
\end{align}
Set $W(s)=(1-r)B(s)+r(s-Q)$ and define $c,c_H$ by
\[
 A(c)=W(c),\qquad Q+R(c_H)=c_H,\qquad c,c_H>0 .
\]
For $\delta>0$ let $N_n(y,\delta)$ count half-open ternary cells of depth $n$ in one period meeting $\{|L_n g-y|\le\delta\}$. Write $\one(y)$ for the common value of the lower and upper limits of $\log N_n(y,\delta)/(nQ)$ as $n\to\infty$, followed by $\delta\downarrow0$, when they agree.

\begin{theorem}[Persistence and one deadline]\label{mainfree}
The roots are unique. For the unrestricted level sets,
\begin{align*}
 \HH E_y&=H_*(y) && (|y|\le R'(c_H)),& .644&<R'(c_H)<.659,\\
 \PP E_y&=D_*(y) && (|y|\le A'(c)),& .62530&<A'(c)<.62533.
\end{align*}
These are sufficient ranges. Both dimensions are one at zero, and
\begin{equation}\label{sep}
 \HH E_y<\PP E_y\qquad(0<|y|\le .671).
\end{equation}
For $y\in K$ on the diagonal,
\begin{equation}\label{deadline}
 \one(y)=1+\frac{A(c)-cy}{Q},\qquad
 \PP E_y<\one(y)-.000413 .
\end{equation}
Table~\ref{tab:main} gives strict enclosures.
\end{theorem}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$y$ & $H_*(y)$ & $D_*(y)$ & $\HH E_y$ & $\PP E_y$\\
\midrule
$2/3$ & $(.53280,.53297)$ & $(.5338377,.5338379)$ & $(.53280,.533522)$ & $(.5338377,.537085)$\\
$.70$ & $(.47390,.47424)$ & $(.4757077,.4757078)$ & $(.47390,.480170)$ & $(.4757077,.486892)$\\
$.75$ & $(.37209,.37315)$ & $(.3764506,.3764507)$ & $(.37209,.400142)$ & $(.3764506,.410626)$\\
\bottomrule
\end{tabular}
\caption{The two starred values are attained under \eqref{cutoff} with $(Z,\alpha)=(.81,0)$. The positive one-deadline exponents exceed $.53749,.48822,.41432$, respectively. At $.70$ separation for the restricted set follows, while the unrestricted intervals intersect.}\label{tab:main}
\end{table}

The persistent dimension statements of Theorems~\ref{mainlaw}--\ref{mainfree} hold locally in every open interval. They also apply to initial points $(\phi(x),x)$ on $[0,1]$ with $\phi$ real $C^1$ and $0<\inf|\phi'|\le\sup|\phi'|<\infty$, using parameter dimension. In particular the same persistent upper bound compares the packing dimension on every such graph with the \emph{positive diagonal} count in \eqref{deadline}. We do not claim a formula for the corresponding one-deadline count on a general graph or at negative means. The map $(u,v)\mapsto(u,v+1/2)$ commutes with $T$, preserves both entropy rates and reverses $g$. Thus we can apply upper inequalities to reflected laws and construct lower sets for the reflected prescriptions separately.

\paragraph{Background and proof plan.}
Barral and Feng \cite{BF} develop weighted pressure on shifts with a factor. Reeve \cite[Theorems 5--6]{Reeve} gives a packing variational principle for ambient self-affine level sets, with separate entropy optimizations. On a fixed curve, the entropy of a slow word constrains a fast word from an earlier interval of time. Algom's simultaneous equidistribution theorem \cite[Theorem 1.1]{Host} covers a product law with fast Haar for almost every point of a positive-entropy ergodic slow law on the diagonal. Chang, Li and Wu \cite[Theorem 1.7]{CLW} study level sets for the sum of dimensions of two orbit closures. For independent bases their Hausdorff dimension is $(s-1)_+$ at sum $s$. Our prescribed statistic specifies the full joint law, including dependence between the two names. The upper bound uses the component distribution of conditional entropy, and the lower bound has to produce enough words for each imposed translation.

There is a separate large-deviation question at a single deadline. Theorems A and B of Aistleitner et al.\ \cite{AGKPR} treat diverging frequency ratios and pure integer powers, respectively. Here the ratios tend to three and the frequencies satisfy a recurrence with reducible minimal polynomial $(X-2)(X-3)$. This also lies outside the irreducible recurrence hypothesis of the cumulant theorem in \cite[Theorem C]{AKP}. Section~\ref{single} gives a local exponent on $K$ even though the limiting pressure has unequal one-sided derivatives. We make no claim of a full large deviation principle.

To see why the two optimizations arise, suppose a ternary prefix has length $a$. It already locates the binary expansion through about $a/r$. Extending the ternary prefix by $m$ places writes about $m/r$ new binary places. The fast choices depend on the \emph{current} binary digits, but they must also pay for any deficit in those \emph{later} binary places. A constant law pays the entire deficit. At selected deadlines one can arrange for the last fraction $1-r$ of the ternary digits to write unrestricted binary statistics. This saves that fraction of the deficit. For upper bounds the count of possible continuations must allow the case of one surviving word even when the signed entropy difference is negative.

Section~\ref{overlap} passes from Algom's upper slicing theorem to a finite strip estimate, then uses a convolution theorem of Rossi and Shmerkin to obtain a lower bound at every translation. Sections~\ref{realize} and \ref{code} construct nested choices and count prefixes. Sections~\ref{thermo} and \ref{restricted} use pressure to select laws and control component errors. Sections~\ref{relax} and \ref{single} calculate relaxed bounds and the one-deadline exponent. Section~\ref{numbers} certifies the numerical comparisons. Section~\ref{arith} treats a class of exceptional alignments. Section~\ref{tree} gives an exact infinite optimization retaining positions and all prefix tests.

\section{Uniform overlap at a prescribed translation}\label{overlap}
Let $U,V\ge2$ be integers with $\log U/\log V$ irrational. Depths $n,l$ are matched if $l\log V=n\log U+O(1)$ with a fixed error bound. Slopes range over a compact subset of $\R\setminus\{0\}$. All uniform assertions here fix the bases, the matching error, the slope range and any strip constant. Each digit position has its own nonempty list of allowed digits. Lists may be chosen from previous history but must be fixed across the candidates in one application.

\begin{lemma}[Finite strips]\label{strip}
Suppose all first lists have size at most $U^a$ and all second lists size at most $V^b$, with $0\le a,b\le1$. The number of allowed rectangle pairs of depths $n,l$ meeting
\[
 \|y-t-\lambda x\|_{\T}\le C U^{-n}
\]
is at most $U^{n((a+b-1)_++o(1))}$, uniformly in lists, slopes and translations. Here $\|\cdot\|_\T$ is distance to the nearest integer. Cells may be closed.
\end{lemma}
\begin{proof}
It suffices to work with a lifted line, since only boundedly many translates matter. Extend the lists indefinitely. For each infinite pair of lists the product of their compact digit sets has intersection with any such line of upper box dimension at most $\sigma=(a+b-1)_+$ by \cite[Theorem 1.7(1)]{Algom}. Order the bases with the larger first. For proper size bounds use the catalogues of all nonempty subsets up to those bounds. They have at least two entries each, contain proper subsets, and the estimate applies to \emph{every} sequence of catalogue indices. With a full size bound on one side, count directly on the other side, since each of its cells meets only boundedly many partners in the strip.

Here are details of uniformity. Enlarge the absolute slope range to $[a_0,b_0]$ with $b_0/a_0\ge V$. For horizontal depth $j$ use vertical depth
\[
 l_j=\left\lfloor\log_V(U^j b_0/|\lambda|)\right\rfloor .
\]
The magnified slope stays in this range. For fixed lists and a line, at all large $j$ the number of rectangles whose \emph{continuing compact pieces} hit the line is at most $U^{j(\sigma+\epsilon)}$. Indeed each covering ball of radius $U^{-j}$ meets boundedly many rectangles. Use slack in $\epsilon$ and impose the bound also at depths $l_j\pm1$ for large $j$. This handles jumps of the floor as the slope varies. At one such depth the finitely many misses persist for nearby data and a positive strip width, by Hausdorff continuity of digit sets in the list sequences. Compactness of the sequence spaces, slopes and relevant intercepts now gives depths between $1$ and a fixed $J$ and a common positive width.

Iterate on shifted lists, normalizing each surviving rectangle. At cumulative horizontal depth $k$ the vertical magnification is at most $(b_0/a_0)U^k$ by the slope bound. Each terminal rectangle counted in the question contains a continuation within $O(U^{-n})$ of the line. Use this enlarged strip and stop as soon as $k\ge n-C_0$, with $C_0$ large enough for the width and the overshoot $J$ and to stay within both terminal depths. The sum of $U^{-k(\sigma+\epsilon)}$ over the stopping rectangles is at most one by induction. Refining the bounded remainder and then letting $\epsilon$ decrease proves the claim.
\end{proof}

For a list of probability vectors $p_i$ on the $U$ digits put
\[
 f_n(x)=U^n\prod_{i=1}^n p_i(x_i)
\]
on the half-open cells, periodically, where $x_i$ is the $i$th digit. Write $g_l$ for the analogous density with vectors $q_j$ in base $V$ in this section.

\begin{theorem}[Two-sided estimate]\label{both}
Use fixed finite families of strictly positive vectors, each assigning equal probabilities to its two extreme digits. Fix $a,b\in[0,1]$ with $a+b\ge1$ and suppose $\max p_i\le U^{-a}$, $\max q_j\le V^{-b}$ at all positions. Then
\begin{equation}\label{ov}
 \log Z_n(t)=o(n),\qquad
 Z_n(t)=\int_0^1 f_n(x)g_l(t+\lambda x)\,\dd x
\end{equation}
uniformly in matched data, including the translation.
\end{theorem}

\begin{proof}
\emph{Upper bound.}
A probability vector capped by $1/R_0$ for an integer $R_0$ is a mixture of uniform probabilities on $R_0$-sets. At a vertex of the capped simplex two interior coordinates would admit a perturbation, and exactly one is impossible. Group $h$ places, using $R_0=\lfloor U^{ha}\rfloor$ and its vertical analogue. The loss in each exponent is $O(1/h)$. For each product of uniform lists apply Lemma~\ref{strip} in bases $U^h,V^h$. If the rounded exponents are $a',b'$, multiplying by the two densities and a horizontal cell length gives an upper exponent $(1-a'-b')_+$ in units $n\log U$, up to $o(1)$ at fixed $h$. Incomplete groups cost $O(h)$ in logarithms. Let $n$ and then $h$ tend to infinity. This upper estimate works for arbitrary digit probabilities with the given caps.

\emph{Weights and cuts.}
We can use $1\le\lambda<V$ and the unique $l(k)$ with
$\lambda_k=\lambda V^{l(k)}U^{-k}\in[1,V)$. Other positive slopes reduce to this by first splitting at a bounded horizontal depth and taking a matching nonnegative vertical depth. Indeed, for a positive slope take fixed $k_0$ large enough that some bounded $l_0\ge0$ gives $\lambda V^{l_0}U^{-k_0}\in[1,V)$. In each horizontal child the vertical suffix starts at the rescaled offset modulo one. Dropping the initial factors changes the integral by a bounded ratio, leaving an average of normalized problems. Any bounded terminal depth change also costs $O(1)$ in logarithms by positivity. Reflection of the horizontal digit vectors handles negative slopes. Enlarge the fixed families for this if needed.

Write
\[
 w_k(i,t)=U^{-k}f_k(i/U^k)g_{l(k)}(t+\lambda i/U^k),
 \quad 0\le i<U^k,\qquad S_k(t)=\sum_i w_k(i,t).
\]
Adjacent vertical cell weights have bounded ratio since carries through extreme digits preserve their weights. Thus $S_k\asymp Z_k$ and, for $n=k+m$,
\begin{equation}\label{splitw}
 w_n(iU^m+j,t)\asymp w_k(i,t)\,
 w_m(j,\{V^{l(k)}t+\lambda_k i\}).
\end{equation}
Suffix expressions always use the remaining lists and slope $\lambda_k$. This follows by varying the vertical prefix argument by at most $V$ cells, while suffix arguments are exact. All comparison constants are independent of the cut. Changing one base-$V$ digit of $t$ changes $\log w_k(i,t)$ by $O(1)$, since addition at one place has one possible carry or borrow chain. A displacement $O(V^{-l(k)})$ also has bounded cost.

\emph{A restricted entropy maximum.}
Uniform $t$ gives $\int S_k(t)\,\dd t=1$. The upper bound puts $S_k\ge1/2$ on a set of length at least $\exp(-o(k))$. The bounded differences inequality applied to $\log S_k$ gives
\begin{equation}\label{avg}
 \int\log S_k(t)\,\dd t\ge-o(k)
\end{equation}
uniformly. Indeed the $l(k)$ independent digits and the final uniform remainder have bounded effects, so deviations of size $\epsilon k$ have probability at most $2\exp(-c_\epsilon k)$, by the exponential martingale bound for bounded increments.

Fix a large block length $h$. At every node of the tree of successive disjoint horizontal $h$-blocks require each of the $U^h$ child probabilities to be at least $\rho>0$. Choose $\rho=\rho(h)$ sufficiently small to admit every $w_h(\cdot,t)/S_h(t)$, possible by positivity and finiteness. For multiples of $h$ let
\[
 W_n^o(t)=\max_p\{\Ent(p)+\EE_p\log w_n(I,t)\}\le\log S_n(t),
\]
where $p$ ranges over the admissible trees and $\Ent$ is Shannon entropy. The feasible set is compact and independent of $t$. The maximum is a step function with the same bounded differences.

For $n=k+m$ with both parts divisible by $h$, the chain rule for entropy and \eqref{splitw} give
\begin{equation}\label{chain}
 W_n^o(t)=\max_p\{\Ent(p)+\EE_p\log w_k(I,t)
    +\EE_p W_m^o(\{V^{l(k)}t+\lambda_k I\})\}+O(1),
\end{equation}
where $p$ now ranges over prefix trees. All suffix trees can be chosen separately.

For a trial tree at each block read just the first $l(h)$ digits of the incoming offset, with the current slope used to determine $l(h)$. Sample the child from the normalized weights at the left endpoint of that offset cell. Entropy plus expected true log weight at this step is at least $\log S_h(t)-O(1)$. For uniform incoming offset, the unread tail is uniform conditional on the digits read and the sampled index. In fact if the incoming offset is $t=(D+u)/V^{l(h)}$, the index $I$ uses only $D$ and fresh randomness. The new offset $\{u+\lambda_h I\}$ is uniform conditional on $D,I$, even though for a fixed original $t$ the offsets are path dependent. Thus by \eqref{avg} and \eqref{splitw}
\[
 \int W_n^o(t)\,\dd t\ \ge -n\big(o_{h\to\infty}(1)+O(1/h)\big)
\]
for every multiple of $h$. The trial tree for each fixed original $t$ is feasible.

\emph{A common prefix law on a cell.}
Suppose the lower bound fails by $2e>0$ per letter along a subsequence. Truncating to multiples of fixed $h$ costs $O(h)$ by the bounds on the factors. Fix $h$ so the average loss above is less than $e/4$. Write
\[
 -C_*=\liminf_{\substack{n\to\infty\\h\mid n}}
       \inf_{\mathrm{data},t} W_n^o(t)/n .
\]
Here data comprise the two lists and normalized slope. Then $e\le C_*<\infty$ by comparison with the unrestricted maximum and the uniform trial. The set where $W_n^o\le-en/2$ is exponentially small by bounded differences. Define, over these same multiples,
\[
 -\alpha=\lim_{\epsilon\downarrow0}\limsup_n \frac1n
 \log\sup_{\mathrm{data}}
 |\{t:W_n^o(t)\le(-C_*+\epsilon)n\}|.
\]
We have $0<\alpha<\infty$. For the second inequality take near-minimizing lengths in the definition of $C_*$. For each fixed $\epsilon>0$ a whole terminal offset cell of length $V^{-l(n)}\asymp U^{-n}$ lies below the threshold eventually along them, by bounded cell oscillation. Thus $\alpha\le\log U$. In particular a set with tolerance $o(n)$ above $-C_*n$ has length at most $\exp(-\alpha n+o(n))$ uniformly, by first fixing $\epsilon$. There are lengths $N\to\infty$, one data choice per length and tolerances $o(N)$ attaining length at least $\exp(-\alpha N-o(N))$ by diagonal selection.

At a cut $N=k+m$ with both parts comparable to $N$ and divisible by $h$, \eqref{chain} and the uniform suffix lower bound $-C_*m-o(N)$ force the selected offsets to have $W_k^o\le-C_*k+o(N)$. The union of their prefix offset cells has length at most $\exp(-\alpha k+o(N))$, using bounded cell oscillation. In some cell the selected offsets occupy at least $\exp(-\alpha m-o(N))$ of the cell length. Rescale that subset to $A_0$ by $t\mapsto\{V^{l(k)}t\}$. Take a single optimizer $p$ of the prefix problem at a representative. Its prefix payoff throughout the cell is at least $-C_*k-o(N)$. For precision, let $\varepsilon_N\downarrow0$ dominate the errors divided by $N$ in the selected upper bound, this prefix lower bound, the uniform suffix lower bound and the cut defect. By \eqref{chain}, at every point $x$ of $A_0$ the variable
\[
 W_m^o(\{x+\lambda_k I\})+C_*m+\varepsilon_N N,\qquad I\sim p,
\]
is nonnegative and has expectation at most $4\varepsilon_N N$. Apply Markov's inequality with threshold $\sqrt{\varepsilon_N}N$. We obtain one suffix sublevel set $B_0$ at $-C_*m+o(N)$ with
\begin{equation}\label{common}
 \begin{gathered}
 |A_0|\ge e^{-\alpha m-o(N)},\qquad |B_0|\le e^{-\alpha m+o(N)},\\
 \Pr_{I\sim p}\{\{x+\lambda_k I\}\in B_0\}\ge1-o(1)
 \quad(x\in A_0).
 \end{gathered}
\end{equation}
Crucially, the suffix data do not vary with $x$. Cutting $B_0$ again after $m'$ places, where $h\mid m'$ and both parts are comparable to $N$, shows by the same prefix argument that it is covered by at most
\begin{equation}\label{arcs}
 O(U^{m'})\,e^{-\alpha m'+o(N)}
 \quad\text{arcs of length }O(U^{-m'}).
\end{equation}

\emph{Choosing a cut.}
Write $\tau=\log U/\log V$ and
\[
 \Delta=\frac{\sum_{p\mid UV}(v_p(U)-\tau v_p(V))_+\log p}{\log U},
\]
where $p$ runs over primes. The signed sum vanishes, and the valuations cannot all cancel by irrationality. In particular for $d=k_1-k_2$ and $l=l(k_1)-l(k_2)=\tau d+O(1)$, the log of the reduced denominator of $V^l/U^d$ is
\[
 \sum_{p\mid UV}(d\,v_p(U)-l\,v_p(V))_+\log p
   =d\Delta\log U+O(1).
\]
The numerator has the same estimate. Hence $0<\Delta\le1$, with $\Delta=1$ for coprime bases. Take two cuts with suffixes nearest $N/20,N/10$ in multiples of $h$, indexed so $k_1>k_2$. Both cuts use the same original data. The ratio of their slopes is $V^{l(k_1)-l(k_2)}/U^{k_1-k_2}$. Since $k_1-k_2=N/20+O(h)$, its reduced numerator and denominator are both $U^{\Delta N/20+O_h(1)}$.

For each slope choose a reduced Dirichlet approximant $a_j/b_j$ with $1\le b_j\le U^{k_j}$ and error at most $1/(b_j U^{k_j})$. If both denominators were smaller than $U^{\Delta N/100}$, the ratio of the approximants would have height $O(U^{2\Delta N/100})$. It cannot equal the true ratio, and rational separation by the reciprocal product of the denominators contradicts the approximation error $O_h(U^{-.9N})$. Use a cut with $b_j\ge U^{\Delta N/100}$ and set $m'=h\lfloor\Delta N/(200h)\rfloor$. For this cut every arc of length $O(U^{-m'})$ captures $O(U^{k-m'})$ of the first $2U^k$ rotation points, uniformly in the initial phase. Each run of $b_j$ consecutive points lies within $1/b_j$ of a translated $b_j$-grid, with the same upper count for a partial run. Both $m'$ and $m-m'$ meet the requirements of \eqref{arcs}.

\emph{Convolution before projection.}
Put $L=U^k$. For $\theta\in\T$ define integer sets
\[
 F_\theta=\{0\le j<L:\{\theta+\lambda_k j\}\in A_0\},\qquad
 G_\theta=\{0\le j<2L:\{\theta+\lambda_k j\}\in B_0\}.
\]
By \eqref{arcs} we have $\#G_\theta\le L e^{-\kappa N}$ for a fixed $\kappa>0$ eventually. Ordinary integer addition and \eqref{common} give
\begin{equation}\label{pull}
 (1-o(1))\#F_\theta\le
 \langle\ii_{F_\theta}*p,\ii_{G_\theta}\rangle\le\#G_\theta ,
\end{equation}
the latter inequality by the sup norm. We apply \cite[Proposition 3.1]{RS} with exponent two. On the mesh $2^{-s}$ in $[0,1)$, convolution with a uniformly perfect probability of support diameter bounded below saves a factor $2^{-\epsilon s}$ in the discrete $\ell^2$ norm of a probability of norm $>2^{-s(1-\eta)/2}$. Here $\eta>0$ and the perfectness constants are fixed, and $s$ is sufficiently large.

Embed integers by multiplication by $2^{-s}$ with $s=\lceil\log_2 L\rceil$. By \eqref{pull}, $\#F_\theta\le2L e^{-\kappa N}$ eventually. Since $s\log 2\le N\log U+O(1)$ we may take $0<\eta<\min(1,\kappa/(2\log U))$. For nonempty $F_\theta$ its uniform probability then has norm $(\#F_\theta)^{-1/2}>2^{-s(1-\eta)/2}$. The support diameter of $p$ is at least $1/4$ eventually. To check uniform perfectness in integer units take a ball of radius $t\ge1$ meeting the support. For $D=U^h$ it meets at most four aligned blocks of size the smallest power of $D$ at least $t$, unless it already covers the support after dilation by $4D^4$. In the third ancestor of a heaviest intersected block there is a block of the same size disjoint from the ball, of mass at least $\rho^3$ times that heaviest mass. The dilation contains this ancestor. If the ancestor exceeds the tree the dilation covers the support. Thus whenever the enlarged ball misses part of the support, mass grows by at least the factor $1+\rho^3/4$, down to the mesh. This is the discrete perfectness condition with $\gamma=\log_2(1+\rho^3/4)$ and dilation increased to a power of two. Both constants are fixed independently of $N$ and $\theta$.

By the cited result and Cauchy--Schwarz the middle of \eqref{pull} is at most
$2^{-\epsilon s}\sqrt{\#F_\theta\,\#G_\theta}$. Square and cancel $\#F_\theta$ when positive, then integrate in $\theta$. The counts integrate to $L|A_0|$ and $2L|B_0|$, respectively. Hence
\[
 (1-o(1))^2 |A_0|\le 2^{1-2\epsilon s}|B_0|.
\]
This contradicts \eqref{common} since $s$ grows linearly with $N$. The block length and its possibly very small probability floor were fixed before taking this limit.
\end{proof}

\begin{cor}[Words with few errors]\label{words}
Let the two lists at every position have sizes at least $U^a,V^b$ respectively, with $a+b>1$. Each list is full or omits both extreme digits. For each $\delta>0$ and all sufficiently large matched depths there are at least $U^{n(a+b-1-\delta)}$ horizontal cells with at most a fraction $\delta$ of mistakes on each side of the line $y=t+\lambda x$ modulo one. The vertical assertion holds throughout each retained cell.
\end{cor}
\begin{proof}
Mix each uniform list with a small fixed proportion of the full uniform law. This preserves the caps and balances endpoints. Multiply the weights on mistakes on one side by $e$ and renormalize, doing the two sides separately. With sufficiently little mixing the new caps still satisfy the hypothesis of Theorem~\ref{both} and the log normalizers per digit are below $\delta/4$. For example, over points with more than $\delta n/2$ horizontal mistakes the original integral is at most $e^{-\delta n/2+n\delta/4}$ times the modified integral, which is $\le e^{o(n)}$ by the upper estimate. The vertical factor is $e^{-\delta l/4}$ in the analogous comparison and $l\asymp n$. The original integral is at least $\exp(-o(n))$. Each horizontal cell contributes at most $O(U^{-n(a+b-1)})$ by the original caps. Passing from a witness to the whole cell changes the vertical index by a bounded number of units. Each carry changes mistake status at most at its trigger, because the two extreme digits have the same status. This absorbs the remaining tolerance.
\end{proof}

There need not be even one exact match. In bases $9,8$, the lists $\{1,2,3\}$ have exponent sum above one, yet $[1/9,4/9]+.45$ misses $[1/8,4/8]$ at slope one.

\section{Prescribing statistics through every prefix}\label{realize}
In this and the next section the proof works with any integers $2\le p<q$ of irrational log ratio in place of $2,3$, with $P=\log p$, $Q=\log q$ and the corresponding $T,r,F,b$. Use the initial point $(\phi(x),x)$ as in Section~\ref{intro}. Code by the one-sided full shift of digit pairs indexed from time zero, using terminating expansions when a choice is needed. Evaluation is continuous to the torus, intertwines the maps and has an equivariant canonical section. On each side the two possible length-$n$ names are neighbors, including the wrap. Thus all invariant lifts preserve entropy rates, by a bounded conditional block entropy comparison in both directions with the canonical names. The latter partitions generate. The same applies to slow entropy. Ergodic components project to ergodic components, by the ergodic theorem and uniqueness of decomposition.

Joint, slow and conditional entropy rates are affine under ergodic decomposition. The conditional rate is
$\inf_k k^{-1}\Ent(V_0^{k-1}\mid U_0^{k-1})$ for slow and fast names $U,V$, by subadditivity. Hence it and the two ordinary rates are upper semicontinuous on symbolic laws. Compactness of lifts gives the same on geometric laws. We use the countable-cover characterization of packing dimension as the infimum, over countable covers, of the supremum of the upper box dimensions of the pieces. Mesh intervals suffice for all the dimensions here, by bounded overlap at comparable scales.

Set $N_i=\lfloor r^{-i}\rfloor$ and $J_i=[N_i,N_{i+1})$, ignoring a finite beginning. An interval of time denotes its integer positions in sums.
\begin{prop}[Forward construction]\label{forward}
Assign to $J_i$ a law $\mu_i$ from a fixed finite collection, with
\[
 d_i^+=F(\mu_i)-b(\mu_{i+1})\ge\gamma>0 .
\]
In any open parameter interval there is a probability $\nu$ such that for its paths, apart from grid endpoints, every continuous test $D$ satisfies uniformly over initial subintervals $I$ of $J_i$
\begin{equation}\label{prefix}
 \sum_{j\in I} D(T^j(\phi(x),x))=|I|\mu_i D+o(N_i).
\end{equation}
For all occupied depth-$n$ fast cells $I_n$,
\begin{equation}\label{info}
 -\log\nu(I_n)\ge Q\sum_i |J_i\cap[0,n)|d_i^+-o(n).
\end{equation}
Thus for any full measure set the liminf and limsup of $n^{-1}\sum_i|J_i\cap[0,n)|d_i^+$ bound its Hausdorff and packing dimensions from below, respectively.
\end{prop}
\begin{proof}
\emph{Word lists.}
For each law and small $\epsilon>0$ we can choose a common large length $w$ with at least $p^{w(1-b-\epsilon)}$ slow words, each with at least $q^{w(F-\epsilon)}$ conditional fast completions. Every pair represents the law to accuracy $\epsilon$ on a given finite set of short cylinders, with boundary positions discarded. Neither word is extreme. Indeed choose a long length $l$ so block entropy rates approximate their limits and the proportion of positions within one test length of a boundary is small. Concatenate many independent samples of the true $l$-pair distribution. The law of large numbers applies to slow and conditional information and the within-block frequencies, whose expectations follow from invariance. Retain slow words of typical probability with conditional good mass at least $1/2$. Their mass tends to one, so the upper bounds for typical individual probabilities give the two counts after absorbing constants. A fixed short marker containing two different digits on each side rules out both extreme words at vanishing cost. This argument applies to mixtures without an ergodicity assumption.

\emph{What the parent knows.}
Fix $B_0$ so that $p^{N_{i+1}-B_0}q^{-N_i}\sup|\phi'|<1$ for all $i$, possible since $N_{i+1}-N_i/r=O(1)$. At depth $N_i$ the parameter cell thus determines the slow prefix of length $N_{i+1}-B_0$ up to two consecutive possibilities, allowing a wrap. Use a fixed word grid from each shell start. Choose a representative and mark as spoiled the failed slow words, the end words and all words varying on this parent. The varying words along a carry are extreme in the representative, except for a bounded number of trigger or boundary words. Thus this costs at most the previous failures plus a bounded number. Keep these marks fixed for the shell. In the first shell leave the current fast lists full, still writing the next slow prescription. Subsequent fast lists consist of the completions for the frozen words, with full lists at spoiled positions.

\emph{The new choices.}
Divide $J_i$ into fast pieces of length $M$, leaving a remainder shorter than $M$. For a piece $[a,a+M)$ the slow prescription is for the \emph{next} law on
$[\lfloor a/r\rfloor,\lfloor(a+M)/r\rfloor)$, up to bounded shell end discrepancies. In a parent $x=x_0+q^{-a}v$, the new slow variable at depth $b_0=\lfloor a/r\rfloor$ is, modulo one,
\[
 p^{b_0}\phi(x_0)+p^{b_0}q^{-a}\phi'(x_0)v
       +O(\omega(q^{-a})),
\]
where $\omega$ is a modulus of continuity of $\phi'$. Slopes stay in a compact nonzero range. At fixed $M$ take $a$ so late that $q^M\omega(q^{-a})\le1$. The discrepancy in vertical terminal indices is bounded, so the carry argument of Corollary~\ref{words} applies also to the graph.

To align grids discard partial words at each end on each side. At the adjusted horizontal start split the parent into the corresponding bounded number of cells, and rescale the vertical variable to its adjusted start. The slope bounds may now depend on word lengths. The two depths are still matched up to a bounded error. Apply Corollary~\ref{words} with bases $q^{w_i},p^{w_{i+1}}$, where $w_i$ is the word length in shell $i$. At a change of accuracy take $\epsilon$ to be the larger of the two errors. With $H,L$ whole words in the respective grids,
\[
 H w_i=M+O(w_i),\qquad L w_{i+1}=M/r+O(w_{i+1}+1).
\]
Thus the matching error is fixed before taking $M$ large. Retain distinct horizontal cells and complete each to depth $a+M$ in any one way. The exponents can be taken to be $F(\mu_i)-\epsilon$ and $1-b(\mu_{i+1})-\epsilon$, truncated below at zero. Each full piece therefore has at least
\[
 q^{M(d_i^+-O(\epsilon))}
\]
distinct fast children at every parent, taking the mistake tolerance at most $\epsilon$ and $M$ sufficiently large after fixing the lists and word lengths. Discarded end lengths divided by $M$ can be made below $\epsilon$. Both whole-cell errors and linearization triggers are included in this budget by increasing $M$. The new slow lists are imposed even where the current slow words failed. The slow errors are charged once on a piece, uniformly over its descendants.

\emph{Limits between boundaries.}
Choose errors decreasing to zero with increasing finite cylinder tests. At level $j$ first fix the word lengths for levels $j,j+1$. Then choose piece lengths for both transitions $j\to j$ and $j\to j+1$, uniformly for the finitely many law pairs used. Require the discarded lengths, the bounded carry losses in words times their lengths, and the rounding errors each to be at most the level error times $M$. Choose a start bound for each transition so $M\le N_i/j$ and the modulus condition holds at all starts thereafter. Start level $j+1$ only when the preceding shell meets the bound for the incoming transition and the new shell meets both outgoing bounds. These bounds are finite and can be set in advance. Each level lasts finitely many shells, as many as necessary.

Write $M_i$ for the resulting piece length and $\eta_i$ for the level error at shell $i$. For any fixed cylinder indicator, uniformly for $0\le t\le |J_i|$, the error on the first $t$ positions is
\[
 O\big((\eta_{i-1}+\eta_i)N_i+M_{i-1}+M_i\big)=o(N_i).
\]
Indeed the previous shell writes the current slow words, with $O(\eta_{i-1}N_i+M_{i-1})$ spoiled positions including its last remainder and the freezing loss. Charge the entire current budget of failed fast words and test boundaries even for a short prefix, and allow one unfinished piece. On complete good pairs the test error is at most $\eta_i$ per position on average. This proves \eqref{prefix} by continuous approximation.

Choose children uniformly at each piece and leave remainders free. Inside a piece use the mass at its beginning as an upper bound. For $n=N_i+t\in J_i$ the resulting lower bound on information divided by $Q$ is
\[
 \sum_{k<i}|J_k|d_k^+ +t d_i^+
    -O\left(1+\sum_{k\le i}(\eta_k N_k+M_k)\right).
\]
The sum of errors is $o(n)$ uniformly in $t$, since $M_k/N_k\to0$ and $\sum_{k\le i}N_k=O(N_i)$. This proves \eqref{info} even immediately after a change of accuracy. Start inside any chosen fast cylinder. Branching gives a nonatomic measure, and the grid exceptions are countable by monotonicity of $\phi$. The Hausdorff conclusion follows by bounding interval masses. For packing, along a common subsequence attaining the upper limit, every set of strictly smaller upper box dimension has outer mass zero by counting its meeting cells. Apply the countable-cover formula.
\end{proof}

For a constant law this proves the lower assertion in Theorem~\ref{mainlaw} when $F>b$. If $F=b$, use at accuracy level $j$ the law
$\mu_j=(1-\epsilon_j)\mu+\epsilon_j m$, with $m$ product Haar and $\epsilon_j=1/(j+1)$. A step to $j'=j$ or $j+1$ has surplus
$\epsilon_j(1-F)+\epsilon_{j'}b\ge\epsilon_{j'}$.
At level $j$ make the \emph{total} loss in the piece exponent less than $\epsilon_{j+1}/2$ and take $M$ large enough to give at least two choices on either transition. Only these two possible transitions are needed per level, so the same delay rule applies. Infinitely many branching pieces exclude atoms, and \eqref{prefix} summed over shells gives the target law. This is one construction converging to the boundary law.

\section{An upper code with a free threshold}\label{code}
We use subprobabilities on fast words at depth $n$. A description of probability $p$ has cost $-\log p$ in nats. A choice from $M$ possibilities costs $\log M$ by the uniform distribution. Consecutive choices multiply probabilities. If several descriptions yield a word, add their probabilities. A countable mixture with fixed positive weights permits any fixed choice of code at an additive constant cost. Thus a description may be selected using digits beyond the deadline, provided decoding produces the fast word using only the description.

Write $C_n(x)$ for the cost of the resulting depth-$n$ word. If $\liminf C_n(x)/(nQ)\le D$ on a set, its Hausdorff dimension is at most $D$. Indeed at most $e^{nQt}$ words have cost at most $nQt$, and for $t>D$ these give a limsup cover. A limsup cost bound gives a packing bound by separating the countably many possible starting times for the eventual inequality. We include a literal uniform code.

Consider forward times in $[0,n)$ and the later times in $[0,n/r)$. A region $I_n$ is a union of $o(n)$ intervals with integer endpoints. Take subsequential limits $\rho,\sigma$ of the two measures
\begin{equation}\label{meas}
 \frac1n\int_{I_n}\delta_{T^{\lfloor t\rfloor}(\phi(x),x)}\,\dd t,\qquad
 \frac1n\int_{I_n}\delta_{T^{\lfloor t/r\rfloor}(\phi(x),x)}\,\dd t .
\end{equation}
The parameter may vary with $n$. Both limits are invariant finite measures of the same mass by telescoping. Use $\mathcal E$ linearly on finite invariant measures, including zero. Write $\langle H\rangle_\rho=\int H(\mu)\,\dd\mathcal E_\rho(\mu)$.
\begin{lemma}[Threshold code]\label{thresh}
There is one sequence of codes with the following property. Along any subsequence with simultaneous limits \eqref{meas} for a fixed finite number of regions partitioning $[0,n)$, the limsup of $C_n(x)/n$ along that subsequence is bounded by the sum over regions of
\begin{equation}\label{split}
 \langle(f-x_0)_+\rangle_\rho+
 \langle(x_0-d/r)_+\rangle_\sigma .
\end{equation}
Here $x_0\in[0,Q]$ can be chosen separately for each region after extraction. In particular $x_0=0$ charges only the conditional fast entropy.
\end{lemma}
\begin{proof}
Send endpoints and labels by number and rank, costing $o(n)$ by the binomial bound. Fix a short test length $k$, a word length $h\gg k$ and a piece length $M\gg h$. Cut each region into consecutive length-$M$ pieces with literal ends. At a sufficiently late start $a$ the current slow $M$-word has at most two choices given the preceding fast prefix, since $p^{a+M}q^{-a}\sup|\phi'|\to0$ at fixed $M$. Send its index. The later slow interval has endpoints $\lfloor a/r\rfloor,\lfloor(a+M)/r\rfloor$. There the linearized line used in Proposition~\ref{forward} has error $O(q^{-M})$ for all sufficiently late $a$. Initial exceptions at fixed parameters cost $O_M(1)$.

In a current $h$-word specify the empirical table of all sliding joint $k$-words. Let $X$ be its conditional entropy divided by $k$. Given the slow word, the table permits at most $\exp(hX+O_k(\log h))$ fast words. In fact at least one residue of starting positions modulo $k$ has disjoint conditional type entropy no larger than the sliding entropy by concavity. For each such type use the multinomial bound within each slow class, summing over polynomially many types, residues and the bounded ends. On the later side use the sliding slow table and let $Y$ be its entropy divided by $k$. Its list size is at most $\exp(hY+O_k(\log h))$.

Partition the first list in a fixed order into groups of size at most $\lfloor e^{hx_0}\rfloor$, the second into groups of size at most $\lfloor e^{h(P-rx_0)}\rfloor$. Tables and group indices cost at most
\[
 h(X-x_0)_++O_k(\log h),\qquad
 h(Y-P+rx_0)_++O_k(\log h),
\]
respectively. Once specified, the residual lists are fixed. Their normalized exponents sum to at most one. Lemma~\ref{strip} for the grouped bases bounds the additional cost of choosing the fast continuation by $o(M)$ at fixed $h$, uniformly as $M\to\infty$. Partial groups at the ends can be sent literally at cost $O(h)$, adjusting the slope and strip constant by bounded factors at fixed $h$ as in the lower construction.

On each side choose the residue of $h$-blocks independently in each piece so its cost is at most the average over residues. Sending these choices costs $O(\log h)$ per piece. Thus the displayed costs after summation are bounded by sliding sums over all starts, with rate errors $O_k(\log h/h)$ and end losses $O(h/M)$. Take limits first in $n$ on the digit shifts, extracting further if needed. At fixed parameters the sliding costs are cylinder functions. On the later side the change of variable in \eqref{meas} gives a factor $1/r$, with a bounded rounding loss per piece. In particular the rate there is $(Y-P+rx_0)_+/r$, converging in the successive limits below to $(x_0-d/r)_+$ on components. Let $M\to\infty$ and then $h\to\infty$ with $k$ fixed. By Birkhoff's theorem the tables converge almost surely to component $k$-word tables. Bounded convergence and then $k\to\infty$ give \eqref{split}, with or without ambiguous geometric lifts. A mixture over integer parameters, partition sizes and rational thresholds suffices by continuity. One may take further subsequences at the limsup, so the bound holds for the indicated geometric limits alone.
\end{proof}

For equal unit masses the minimum of \eqref{split} is
\begin{equation}\label{couple}
 \max_{\Gamma}\int (f(\mu)-d(\nu)/r)_+\,\dd\Gamma(\mu,\nu),
\end{equation}
over couplings of the component populations. This is the elementary opposite-quantile rearrangement, related to \cite[\S3.1]{PW}. For $X=f(\mu),Y=d(\nu)/r$ the split dominates $(X-Y)_+$. Couple $X$ increasingly and $Y$ decreasingly on one uniform parameter. Then $\Pr(X>t,Y<t)$ equals the smaller of the two marginal probabilities. Integrate from $0$ to $Q$ and split at a crossing of these monotone functions, ignoring individual endpoints. This gives the minimum, including for atoms. Conditioning on the scalar values lifts this coupling to laws. Optimizing over couplings discards the physical positions.

On $G_\mu$ with $\mu$ ergodic, both full-interval measures in \eqref{meas} converge to $\mu$. Hence \eqref{split} gives the packing upper bound $(F-b)_+$ and completes Theorem~\ref{mainlaw}. Similarly if both marginal empirical laws are prescribed and ergodic, of entropies $h_1,h_2$, both dimensions are
\[
 (h_1/P+h_2/Q-1)_+ .
\]
Indeed each component has those marginals by extremality and $f\le h_2$. The product law gives the lower bound even if it is nonergodic.

\paragraph{Shell convention.}
For a deadline sequence tending to infinity take simultaneous empirical limits $\nu_i$ on
\[
 [r^{i+1}n,r^i n),\qquad i=-1,0,1,\ldots,
 \qquad w_i=(1-r)r^i .
\]
Here $\nu_i$ is normalized to mass one. Rounding endpoints changes no limit. On each shell $i\ge0$ the two populations in \eqref{meas} are $w_i\nu_i$ and $w_i\nu_{i-1}$. One can sum the code bounds with these weights by treating a finite number first and sending the remaining fraction $r^J$ literally, then letting $J\to\infty$. On a persistent path every $\nu_i$ has mean $y$ by subtraction. The prefix limit at $\lfloor r^j n\rfloor$ is $\bar\nu_j=\sum_{i\ge0} w_i\nu_{i+j}$, also for $j=-1$. Countable affinity of decomposition follows by uniqueness.

We will use two cancellation rules. For bounded component function $u$ let $v_i=\langle u\rangle_{\nu_i}$ and $V_j=\sum_{i\ge0}w_i v_{i+j}$. Then
\begin{equation}\label{cancel}
 \sum_{i\ge0}w_i(rv_i-v_{i-1})=-(1-r)v_{-1},\qquad
 \sum_{i\ge0}w_i(v_{i+j}-v_{i+j-1})=V_j-V_{j-1}.
\end{equation}
For packing the first is nonpositive when $u\ge0$. For Hausdorff the second is arbitrarily small from above at some fixed $j\ge0$, since $V_j$ is bounded. The codes at the shifted deadlines $\lfloor r^j n\rfloor$ are available for every fixed $j$. This argument needs no continuity of $u$ on measures.

\section{Pressure and entropy on the product}\label{thermo}
Return to doubling and tripling. For an invariant slow law $\lambda$ define
\[
 a_s(\lambda)=\lim_n n^{-1}\int a_n(s,u)\,\dd\lambda(u).
\]
Use $\beta=1,r$ respectively for $M_\beta=H_*,D_*$ and $C_\beta=R,A$.

\begin{prop}\label{var}
The limits in \eqref{functions} and $a_s$ exist. We have
\begin{align}
 Q+a_s(\lambda)&=\max_{\pi\mu=\lambda}(f+s z),\label{relative}\\
 C_\beta(s)&=\max_\lambda \{a_s(\lambda)-\beta d/r\},&
 QM_\beta(y)&=\inf_{s\in\R}\{Q+C_\beta(s)-sy\}.\label{variat}
\end{align}
For each finite $s$ the joint maximizer of $f-\beta d/r+sz$ is unique, ergodic and fully supported. The functions $A,R,B$ are even, differentiable and strictly convex with continuous derivatives ranging from $0$ to $1$ on the positive ray, approaching $1$ only at infinity. The derivative of $C_\beta$ is the optimizing mean. For ergodic $\lambda$ the relative maximizer in \eqref{relative} is also unique and ergodic.
\end{prop}
\begin{proof}
We give details of the finite-word argument underlying these instances of weighted pressure \cite{BF}. Geometric summation bounds the variation of $s S_n g$ on a joint $n$-cylinder by a constant uniform for bounded $s$. The same holds for $a_n$ on a slow cylinder. Splitting the fast integral into depth-$k$ cells and comparing the first $k$ terms on each cell gives
\begin{equation}\label{defect}
 a_{k+l}(s,u)=a_k(s,u)+a_l(s,2^ku)+O_s(1).
\end{equation}
After integration against any invariant $\lambda$, almost additivity gives a limit with error $O_s(1/n)$ in the average, uniformly in $\lambda$ (compare multiples of $n$). Thus $a_s$ is continuous affine. All these bounds hold on compact tilt intervals.

For clarity, a sequence $L_n$ of bounded cylinder variation and bounded additive defect on a full shift gives weights $w(I)=\exp(\sup_I L_n)$ on $n$-words. Then $w(IJ)\asymp w(I)w(J)$ and $\sum_{|I|=n}w(I)\asymp e^{nH}$ for a constant $H$. Give length-$N$ words probabilities proportional to these weights, average the first $N$ shifts and take a weak limit $\xi$. Splitting on both sides of a fixed inner cylinder, with a vanishing edge fraction, gives
\begin{equation}\label{gibbs}
 \xi[I]\asymp w(I)e^{-|I|H}.
\end{equation}
This implies a uniform product lower bound for two cylinders separated by any gap, by summing through the gap. Approximation of invariant complementary events by cylinder unions implies ergodicity. Integration of \eqref{gibbs} and the finite entropy inequality show that $H$ is the maximum of $h_\nu+\lim n^{-1}\int L_n\,\dd\nu$ over invariant laws, attained by $\xi$. At equality the relative entropies of the $n$-word distributions against $\xi$ are uniformly bounded, by $\Ent_n\ge nh$ and bounded defect. Grouping a cylinder union and its complement then forces absolute continuity, since vanishing $\xi$-mass implies vanishing mass for the other law. Approximation extends this to all events, and ergodicity gives uniqueness. For equal-length cylinders the normalized log integral against uniform digits has limit $H$ minus log alphabet size.

For \eqref{relative}, finite conditional log-sum gives the upper inequality on fast words given each slow word. To see attainment, draw the slow sequence from $\lambda$ and, given it, draw a fast $N$-word with probabilities proportional to $\exp(s S_Ng)$ at fixed cylinder representatives, using the true slow coordinate. Average shifts as above. For any pair of $k$-words $I,J$ the limit $\xi$ satisfies
\begin{equation}\label{condG}
 \xi[I,J]\asymp\lambda[I]\exp\{sS_k g(u,v)-kQ-a_k(s,u)\},
 \qquad (u,v)\in[I,J].
\end{equation}
Indeed split the $N$-sum into three blocks at the ends of the inner word and bound each fast sum by cylinder variation, uniformly in the given slow sequence. The before and after factors cancel between numerator and denominator. Integrate over the slow cylinder, using stationarity. Integration of the logarithm now gives equality. With ergodic slow law, the lower product comparison for two separated cylinders holds with the slow factor $\lambda[I\cap \mathrm{shift}^{-j}I']$ in place of $\lambda[I]\lambda[I']$ at separation $j$ between starts. This follows by summing the middle conditional weights using \eqref{defect} and \eqref{condG}. Averaging in $j$ restores a fixed multiple of the product by slow ergodicity. Thus $\xi$ is ergodic. For an equality law with the same slow projection, the block divergence is bounded as before using conditional block entropy $\ge kf$. This proves uniqueness. Canonical lifts suffice for comparison with geometric laws.

Apply \eqref{gibbs} on the slow shift to $L_n=(r/\beta)a_n$ and on the joint shift to
\[
 L_n=s S_n g+(r/\beta-1)a_n .
\]
Their normalized integrals agree after fast integration. The joint Gibbs marginal has the slow Gibbs bounds by summing over fast words. The first maximization in \eqref{variat} follows from the slow weights. The joint law attains both this maximum and \eqref{relative} by division of the Gibbs bounds. Conversely equality in the combined objective forces both equalities and therefore equality for the joint weights, proving uniqueness. For $B$ use the fast shift at $u=0$. Concavity and upper semicontinuity of the entropy objectives give the last formula of \eqref{variat} by supporting lines, including endpoint limits. In particular the maxima in \eqref{stars} exist.

Reflection in the fast coordinate by translation through $1/2$ gives evenness. Compactness, upper semicontinuity and uniqueness give continuous dependence of the optimizers and differentiation by the two maximizing inequalities. If two tilts shared a derivative, they would share an optimizer. On the all-zero slow word, the ratio of the probabilities of the all-zero and all-one ternary words is $\exp(2ns+O_s(1))$ by \eqref{gibbs}, testing the fixed fast points $0,1/2$. This excludes distinct tilts, also for $B$. Full support excludes mean one. The origin is the only invariant law of mean one, since $u+v=2u+3v=0$ on its support. Testing it, then using entropy upper semicontinuity on maximizing limits as $s\to\infty$, yields
\begin{equation}\label{infty}
 A(s)=s-P-Q+o(1),\quad R(s)=s-2Q+o(1),\quad B(s)=s-Q+o(1).
\end{equation}
This gives the asserted limiting slopes.
\end{proof}

\begin{lemma}[Two bounds for the conditional pressure]\label{caps}
For $s\ge0$ and $\pi\mu=\lambda$,
\begin{equation}\label{peak}
 sz-a_s(\lambda)\le s-B(s),\qquad a_s(\lambda)\le B(s).
\end{equation}
The function $e(s)=B(s)-A(s)$ is nondecreasing for $s\ge0$. For $s>0$ both weighted and ordinary joint optimizers have $b>0$, and $B(s)>a_s(\mathrm{Haar})$.
\end{lemma}
\begin{proof}
The Fourier expansion of $\exp(s\cos(2\pi t))$ has nonnegative coefficients $I_j(s)$, by expanding the exponential. Retaining zero fast frequency leaves nonnegative slow coefficients, giving $a_n(s,u)\le a_n(s,0)$. For the other direction average the exponentials at $v+w,v-w$, bound by their geometric mean from below and use $\cos a\cos b\ge\cos a+\cos b-1$. Integrate $w$ to get $a_n(s,u)\ge sS_ng(u,v)+a_n(s,0)-ns$. Integrate in $\mu$.

For a Haar density tilted by nonnegative multiples of cosine characters, two cosine characters have nonnegative covariance (Ginibre's inequality, see \cite[Appendix C.2]{SS}). Indeed write twice the covariance as the integral of the product of the two differences on independent copies. Substitute the Haar-preserving surjection $(x,y)=(z+w,z-w)$. Each difference becomes $-2$ times a product of sines and each interaction sum twice a product of cosines. Expanding the exponential gives a sum of nonnegative multiples of squares. Adding a positive field times $\cos(2\pi u)$ and sending it to infinity at fixed $n$ thus increases the expected $S_n g$ to the pinned expectation. Integrating in $s$ and taking limits proves monotonicity of $e$.

In the ordinary finite tilt, retain only the interactions at $j,j+1$, $j<n-1$, to bound the expected $\cos(2\pi 2^j u)$ from below. Their phases are Haar independent before tilting by nonsingularity of the integer matrix. For $Z=\exp(2\pi i(u+v))$ we use
\[
 Z^3/(Z\circ T)=\exp(2\pi i u).
\]
The lower bound is $I_3(s)I_1(s)/I_0(s)^2>0$. The shift averages of the finite tilted Haar laws converge to the ordinary optimizer by \eqref{gibbs} and uniqueness. Its slow projection is therefore non-Haar. If the weighted projection were Haar, its slow cylinder bounds would give $a_n(s,u)=nR(s)+O_s(1)$ uniformly. The ordinary slow Gibbs law would then be comparable with Haar and hence Haar. Maximal binary entropy characterizes Haar, so both deficits are positive. Finally $B\ge A>a_s(\mathrm{Haar})$ by the slow variational principle and uniqueness.
\end{proof}

By \eqref{infty} and Lemma~\ref{caps}, $W-A=(1-r)e+r(s-Q-A)$ is strictly increasing from a negative value to a positive one. Likewise $s-Q-R$ is strictly increasing and changes sign. This proves existence and uniqueness of $c,c_H$. For any positive interior mean feasible with slow Haar, uniqueness at the weighted supporting tilt and then evaluation at its optimizing law give
\begin{equation}\label{strict}
 \ha(y)<H_*(y)<D_*(y).
\end{equation}

\section{Selection of laws and restricted spectra}\label{restricted}
\subsection{Slow Haar and a fixed-projection formula}
First we need means strictly above $.78$ with slow Haar. Starting with any pair distribution of this projection, choose a fair slow inverse branch, then the fast inverse branch maximizing $g$, breaking ties measurably. For the old pair $(u,v)$ put $w=\{3u+2v\}$. The two sets of three candidate cosines differ by sign. Their average maximum is half the range of the three cosines at turns $u/2+v/3+j/3$, $j=0,1,2$. Reducing the initial angle modulo $\pi/3$ gives
\[
 H(w)=\frac{\sqrt3}{2}\cos((w-1/2)\pi/3).
\]
The two new values of $w$ differ modulo one by $3/2+2(j_1-j_0)/3$, so their circular distance is at least $1/6$. As a function of distance to zero, $H$ is increasing and concave on $[0,1/2]$. Since the two distances sum to at least $1/6$, the average at the next step is at least
\[
 \tfrac12\big(3/4+(\sqrt3/2)\cos(\pi/9)\big)>.781
\]
by $\cos x\ge1-x^2/2$ and $\pi<22/7$. Every step preserves slow Haar and maps forward to the preceding distribution. Cesàro limits are invariant and have the stated high mean.

For any $0<y\le .78$ an ergodic law $\omega$ of this slow projection, mean $y$ and $F>0$ is available. Interpolate the high law's length-$l$ digit distribution with the uniform pair distribution. Concatenate independent such blocks and randomize the phase uniformly. The slow process stays fair, and cycling the phase with the Bernoulli shift at multiples of $l$ proves ergodicity. The mean is continuous by cylinder approximation. At the high endpoint it approaches the high mean with $l$ by ignoring test crossings. At an interior parameter giving $y$ the conditional block entropy is positive, and its rate is that entropy divided by $l$ since the phase costs at most $\log l$. For zero take product Haar.

Here is a fixed-projection result. Let $E_y[\lambda]$ impose $\pi L_n\to\lambda$ on $E_y$. For an ergodic slow law write $d_\lambda=P-h_\lambda$. Suppose $s\ge0$ and
\begin{equation}\label{fixed}
 y=\partial_s a_s(\lambda),\qquad d_\lambda/r\le Q+B(s)-s .
\end{equation}
Then
\begin{equation}\label{fixedres}
 Q\HH E_y[\lambda]=Q\PP E_y[\lambda]
 = Q+a_s(\lambda)-sy-d_\lambda/r .
\end{equation}
The derivative exists by Proposition~\ref{var} and uniqueness. Every component of any full prefix limit projects to $\lambda$ by extremality, also on the later side of \eqref{meas}. In \eqref{split} choose $x_0=d_\lambda/r$. The bound $f\le Q+a_s(\lambda)-sz$ has right side at least $x_0$ by \eqref{peak}, so clipping costs nothing after subtracting $x_0$. This proves the upper bound. The relative optimizer has the indicated nonnegative surplus and Theorem~\ref{mainlaw} gives the reverse bound. For an interior nonnegative Haar-projection mean, minimize $a_s(\mathrm{Haar})-sy$ at a finite $s\ge0$ by convexity and \eqref{relative}, using a feasible mean above $y$. The deficit vanishes and $Q+B(s)-s>0$ by \eqref{infty} and $B'<1$. This gives the fixed-Haar formula $\ha$ throughout the interior by reflection.

\subsection{Two different tilts}
There is a useful exact test for the normalized weights behind \eqref{fixed}. With $l=n/r+O(1)$, $s,t\ge0$, put
\[
 H_n(v)=e^{sS_n g(u,v)-a_n(s,u)},\qquad
 K_l(w)=\frac{e^{a_l(t,w)}}{\int e^{a_l(t,w')}\,\dd w'},\qquad
 D=s-B(s)+e(t)/r .
\]
\begin{prop}\label{twotilts}
Uniformly in $u$, the offset $z_0$ and slopes $\gamma$ in a fixed compact nonzero range,
\[
 \frac1n\log\int_0^1 H_n(v)K_l(z_0+\gamma v)\,\dd v
 \le (D-Q)_++o(1).
\]
For $D\le Q$ the left side tends to zero uniformly. For $D>Q$ it tends to $D-Q$ at $u=z_0=0$. If $\lambda$ is the slow projection of the ordinary equilibrium at $t$, then $D\le Q$ implies \eqref{fixedres} at $y=\partial_s a_s(\lambda)$, including the boundary.
\end{prop}
\begin{proof}
By the finite estimates in Lemma~\ref{caps}, the log maxima of $H_n,K_l$ are at most $n(s-B(s))+O(1)$ and $le(t)+O(1)$ respectively. Both bounds are sharp to $O(1)$ at the aligned origin. Each log density has bounded oscillation on its own cells and across adjacent cells, by the same geometric estimates, including at the circle seam.

Group both clocks into blocks of $h$ digits. By \eqref{defect} and the bounded errors in the integral pressures, restarting the factors on each block costs $O(n/h+h)$ in the log product, discarding incomplete ends. For $H$ use the corresponding shifted slow point in each block. Replace each block density by its cell averages. Make the two extreme entries equal by averaging them, and at fixed $h$ approximate the resulting probability vectors to within a factor two entrywise by a finite family of positive balanced vectors. This is possible by compactness and strict positivity at fixed $h$. These changes cost $O(1)$ per block, with constant independent of $h$. The two maximum digit probabilities are bounded by
\[
 \exp(-h(Q-s+B(s))+O(1)),\qquad
 \exp(-h(P-e(t))+O(1)).
\]
Thus the sum of the two available exponents in bases $3^h,2^h$ is at least $2-D/Q-O(1/h)$. The upper proof of Theorem~\ref{both}, with excess $(1-a-b)_+$ when the exponents sum to less than one, gives the stated upper bound by taking $n\to\infty$ first, then $h\to\infty$. For $D<Q$ use the lower half as well. At equality $s>0$ since $e(t)<P$ at every finite $t$ by uniqueness of the ordinary optimizer, since the pinned law giving $B(t)-P$ has a different projection. Decrease $s$ slightly, using $B'<1$ and a log change at most $2n|\Delta s|$, and pass to the limit. For aligned inputs integrate on $0\le v\le 3^{-n}$, where the two log maxima hold up to bounded errors. Finally $d_\lambda=a_t(\lambda)-A(t)\le e(t)$, so \eqref{fixed} applies directly.
\end{proof}

\subsection{A common improving projection}
\begin{prop}\label{commonlaw}
There exist a single ergodic slow law $\lambda\ne\mathrm{Haar}$ and $\eta>0$ such that for all $y\in K$ both dimensions in \eqref{fixedres} are at least $\ha(y)+\eta$.
\end{prop}
\begin{proof}
Write $m$ for slow Haar. All minima of $a_s(m)-sy$ for $y\in K$ lie in the interior of a compact interval $[s_0,S]\subset(0,\infty)$. Indeed the derivative at zero is zero by the independent fast Haar optimizer, and the high mean above gives uniform growth to infinity using \eqref{relative}. Choose endpoints with a uniform positive value gap above the minima. The minimum of $B(s)-a_s(m)$ there is some $\kappa>0$ by Lemma~\ref{caps} and continuity.

Fix a large length $h$. Independently in each binary $h$-block use the distribution $(1-t)$ times uniform plus $t$ times the point mass on the zero word. Randomize the phase to obtain the ergodic $\lambda_t$. Then $0<d_{\lambda_t}=O_h(t^2)$ for $t>0$ small, by the block entropy formula and Taylor expansion at uniformity.

To compare $a_s$, start with fair digits and replace one whole block at a time inside a length-$n$ interval. Conditional on replacement by the zero word, the increase in expected $a_n$ compared with a fresh uniform block is at least
\[
 h(B(s)-a_s(m))-O(1).
\]
Indeed cut immediately before and after the block by \eqref{defect}. The past term changes by bounded cylinder variation and the future term is unchanged. The middle term is $hB(s)+O(1)$ on the zero block and has expectation $h a_s(m)+O(1)$ on a uniform block with any given tail. The constants are uniform in $h,n$, the other blocks and the specified tilt interval. The absolute change is also $O(h+1)$. Averaging the replacements, ignoring at most two partial end blocks at cost $O(h+1)$, and taking $n\to\infty$ gives
\[
 t(\kappa-O(1/h))\le a_s(\lambda_t)-a_s(m)\le O(t).
\]
Fix $h$ large, then $t>0$ small. The endpoint gaps and convexity keep all minimizers inside the same interval. Since $\min_{[s_0,S]}(Q+B-s)>0$ by \eqref{infty} and $B'<1$, \eqref{fixed} holds there. The uniform pressure gain exceeds $d_{\lambda_t}/r$ by a fixed positive amount. Minimizing and applying \eqref{fixedres} proves the assertion.
\end{proof}

\subsection{A switch and a component bound}
There is a test for $E_y^{=}$ directly in terms of moving averages. For $x\in E_y$ write $w=(\phi(x),x)$, with $\phi(x)=x$ on the diagonal. Then
\begin{equation}\label{moving}
 x\in E_y^{=}\quad\Longleftrightarrow\quad
 \lim_{l\to\infty}\limsup_{n\to\infty}
 \frac1n\sum_{i<n}\left|\frac{S_lg(T^iw)}{l}-y\right|^2=0 .
\end{equation}
Indeed the inner limsup is the maximum of $\int |S_lg/l-y|^2\,\dd\nu$ over the compact family of prefix limits. At each $\nu$ these integrals tend to $\langle |z-y|^2\rangle_\nu$ by Birkhoff's theorem. If all those limits vanish the convergence is uniform. For each fixed $k\le l$ the integral at length $l$ is bounded above by the one at $k$ plus $O(k/l)$, by averaging the translates of the $k$-average, applying Jensen and using invariance. Continuity at fixed $k$ and a finite cover supply a bounded choice of $k$ making the latter integral arbitrarily small.

Write $f_B(z)=1+\inf_{s\ge0}(B(s)-sz)/Q$ for $0\le z\le1$. By \eqref{relative} and \eqref{peak}, $F\le f_B(z)$ there. Since $B'\ge A'$, the minimizing tilt for $f_B$ is no greater than the one for $D_*$. Hence $f_B-D_*$ is nondecreasing on $[0,1)$ by differentiation of the support formulas. The elementary bounds certified in Section~\ref{numbers} give
\begin{equation}\label{.78}
 f_B(.78)<.447,\qquad D_*(.78)>.3079,\qquad
 (.447-.3079)/r<.221 .
\end{equation}
At the ordinary optimizer $\mu$ of mean $y\in[0,.78]$ we therefore have
\[
 b(\mu)=(F(\mu)-D_*(y))/r<.221,\qquad
 H_*(y)\ge F(\mu)-b(\mu)>.226.
\]
Indeed $D_*$ decreases and $.3079-(1-r).221>.226$. Also $f_B-M_\beta\le\beta(.221)$ on this interval, by the same comparison.

For the Hausdorff lower bound use the weighted optimizer constantly. For packing take successively longer runs of $\mu$, each followed by a jump to $\omega$ and a return to $\mu$ in small steps on the segment between them. On this segment $F-b$ has strictly positive minimum by affinity. Make each return step change $b$ by less than half this minimum. The jump has target deficit zero. All edges thus satisfy Proposition~\ref{forward}. By \eqref{prefix} and geometric summation all prefix limits lie on the segment and have only components of mean $y$. At the end of each run, just before the switch to $\omega$, the last completed shell has weight tending to $1-r$ and its cost uses the new zero deficit. Indeed, at deadline $N_{i+1}$ with $\mu_i=\mu$, $\mu_{i+1}=\omega$, we have $N_i/N_{i+1}\to r$. If the run ending at $i$ has $k$ shells then $N_{i-k+1}/N_{i+1}=O(r^k)$, so its earlier shells have total weight tending to $r$ as $k\to\infty$. Thus \eqref{info} yields the packing lower bound
\[
 (1-r)F(\mu)+r(F(\mu)-b(\mu))=D_*(y).
\]
At positive means the distinct slow laws are visible in the prefix limits $\mu$ and $r\mu+(1-r)\omega$. The constant weighted law gives both lower bounds $H_*$ under slow convergence. Since it is ergodic and $H_*>0$ here, Theorem~\ref{mainlaw} also gives the asserted maximum over single ergodic prescriptions. In fact the union of these generic sets also has both dimensions $H_*$, by the slow-convergence upper bound proved next. Each such point belongs to $E_y^{=}$ and has a limiting slow law.

To prove the upper bounds, use the supporting line
\[
 \ell(z)=M_\beta(y)+(s/Q)(y-z),\qquad C_\beta'(s)=y,
 \qquad u=\min(b,m_0).
\]
We claim that
\begin{equation}\label{capineq}
 \ell(z)+E(z)\ge m_0,\qquad
 F\le\ell(z)+E(z)+\beta u,\qquad E(z)=(s/Q)(z-Z)_+ .
\end{equation}
For $0\le y\le .78$, $Z=.78$, use $m_0=.221$. On $[0,Z]$ the line dominates $M_\beta>.226$. For $b\le m_0$ use the variational bound and for $b>m_0$ use $f_B-M_\beta\le\beta m_0$. For negative $z$ use $\ell(z)\ge1$. Above $Z$ use the bound at $Z$ for $f_B$, since $\ell+E=\ell(Z)$, and the variational bound for small $b$.

For $y\in K$, $Z=.81$, the numerical comparisons in Section~\ref{numbers} allow
\[
 \begin{array}{c|ccc}
 \beta&m_0&1.70\le s\le s_{\max}&M_\beta(.75)>v\\ \midrule
 1&.219&s_{\max}=2.8&v=.37209\\
 r&.247&s_{\max}=2.366&v=.3764506
 \end{array}
\]
Since the supporting line at $y$ satisfies $\ell(.75)\ge M_\beta(.75)$, we have $\ell(.81)\ge v-.06s_{\max}/Q>m_0$. Moreover
\[
 1+(B(1.70)-1.70\cdot .81)/Q<.401<(1+\beta)m_0.
\]
Thus the pinned affine bound at tilt $1.70$ is below $\ell+\beta m_0$ to the left of $.81$, by the ordering of slopes, and below $\ell(.81)+\beta m_0$ to its right. This proves \eqref{capineq} also here.

Use $x_0=Qm_0$ in Lemma~\ref{thresh}. After division by $Q$ the first cost is at most $\ell+E+\beta u-m_0$ and the second equals $m_0-u$. In the $.81$ case $E\le .49\,\ii_{\{z>.81\}}$. The average of the errors over the shells is bounded by $.49\alpha$ at every shifted deadline by \eqref{cutoff} on $\bar\nu_j$. There is no such assumption on each separate shell. At zero exceptions the error vanishes for either ceiling. Now apply \eqref{cancel} with $v_i=\langle u\rangle_{\nu_i}$. The first identity bounds the limsup cost for packing along any extracted sequence. The second bounds the liminf for Hausdorff by shifting along the same sequence. If the slow empirical law converges, every shell has this slow projection, so uniqueness of its decomposition makes $v_i$ independent of $i$. The Hausdorff bound then holds for the limsup as well. This proves Theorem~\ref{maincap}.

Both kinds of restriction have content. At $y\in K$ mix two ordinary optimizers at distinct means in $[0,.78]$ bracketing $y$. Their mixture of mean $y$ has positive surplus and generic points outside $E_y^{=}$. Alternatively mix mass $\epsilon$ at the origin with the ordinary optimizer at $(y-\epsilon)/(1-\epsilon)$. For small $\epsilon>0$ the surplus remains positive, but generic inputs violate the zero-exception ceiling.

\section{What shell populations alone imply}\label{relax}
We give the two upper optimizations explicitly. They drop positional compatibility of the word lists. All costs in this section are in nats. Define
\[
 C_\tau^0(s)=\sup_\mu(sz-\tau d).
\]
In particular \eqref{peak} and \eqref{variat} give
\begin{equation}\label{ctau}
 C_{\beta/r}^0(s)\le s-B(s)+C_\beta(s),\qquad
 C_1^0(t)\le t-(t/w)e(w)\quad(0<t\le w).
\end{equation}
Here the first inequality is for $s\ge0$. For the second inequality multiply the first at $w$, $\beta=r$, by $t/w$, and drop the remaining nonpositive deficit.

\subsection{Stationary relaxation}
Let $\mathcal H(y)$ be the supremum of \eqref{couple} with both populations equal to the decomposition of the same arbitrary law of mean $y$. For $0\le y\le1$,
\begin{equation}\label{Hcap}
 Q\HH E_y\le\mathcal H(y)=
 \inf_{s\ge0}\{\max(s,Q+R(s))-sy\}.
\end{equation}
To see the first inequality, along any extracted shells use the cost at the deadlines $\lfloor r^jn\rfloor$, $0\le j<J$. For a fixed threshold the average cost bound uses the two populations of $J^{-1}\sum_{j<J}\bar\nu_j$ and $J^{-1}\sum_{j<J}\bar\nu_{j-1}$, by affinity. Replacing the second by the first costs at most $Q/J$. Minimize in the threshold before sending $J\to\infty$ and use the liminf. This avoids taking weak limits of component distributions.

For the upper estimate on $\mathcal H$ use $x_0=B(s)-R(s)$, in $[0,Q]$ by testing the pinned projection. Add $sz$ to the two terms of \eqref{split} on a common population. Expanding the positive parts as maxima gives four bounds
\[
 s,\qquad Q+B(s)-x_0,\qquad C_{1/r}^0(s)+x_0,\qquad Q+R(s).
\]
The second equals the last and the third is at most the first by \eqref{ctau}. For $y\le R'(c_H)$ the infimum is $QH_*(y)$, attained by coupling the weighted optimizer to itself. For larger $y$ the infimum is $c_H(1-y)$ by convexity. Mix the self-pair at $c_H$ with the origin paired to itself in proportions giving mean $y$. The origin contributes zero after clipping. This proves equality for the relaxation. In particular the persistent Hausdorff bound is exact through $R'(c_H)$ by the lower construction and the root bounds below.

\subsection{Packing relaxation}
Let $\mathcal P(y)$ be the supremum of
\begin{equation}\label{Pdef}
 \sum_{i\ge0} w_i\EE(f(\mu_i)-d(\mu_{i-1})/r)_+
\end{equation}
over random sequences of ergodic laws indexed by $i\ge-1$ with $\EE z(\mu_i)=y$ at every index. Then $Q\PP E_y\le\mathcal P(y)$ by \eqref{couple}, since the maximizing adjacent couplings can be joined by successive conditional distributions with their common marginals. These are standard Borel spaces. The summable tail permits the finite shell passage described after Lemma~\ref{thresh}.

A convenient one-tilt estimate valid for all $s\ge0$ is
\begin{equation}\label{ordinarycap}
 \mathcal P(y)\le Q+\max(A(s),W(s))-sy.
\end{equation}
Leave $f_0$ as an upper bound for the latest term and use $x_0=e(s)/r$ on the earlier edges. This belongs to $[0,Q]$ by the pinned projection. Shift the second part of each split to its own shell, acquiring factor $r$. With tilt $s$ added, each earlier shell is bounded by
\begin{equation}\label{four}
 \max\{s,\ Q+B(s)-x_0,\ C_1^0(s)+rx_0,\ Q+A(s)-(1-r)x_0\}
 =\max\{s,Q+B(s)-x_0\}.
\end{equation}
The latest has bound $\max\{Q+B(s),Q+A(s)+rx_0\}=Q+B(s)$. Weighting the earlier and latest bounds by $r,1-r$ respectively gives
\[
 r\max\{s,Q+B-x_0\}+(1-r)(Q+B)
   =Q+\max\{W,A\},
\]
which proves \eqref{ordinarycap} after subtracting $sy$. Hence $\PP E_y=D_*(y)$ up to $A'(c)$, including equality, by the switch construction.

For a sharper estimate set
\[
 G(t)=\frac r{1-r}(Q+A(t)-t).
\]
For $1.54\le t\le c$ we have
\begin{equation}\label{Gt}
 e(t)\le G(t)<t-C_1^0(t).
\end{equation}
Indeed $G$ decreases, $G(c)=e(c)$, and \eqref{ctau} with $w=2.5$ and the checked inequality $(1.54/2.5)e(2.5)>G(1.54)$ give the strict side. In particular $x_0=G(t)/r$ lies in $[0,Q]$ since $e(2.5)\le P$.

Apply this threshold to the earlier edges and add tilt $t$ on earlier shells, tilt $s\ge0$ on the latest. The four entries on the left of \eqref{four}, now with $t$ instead of $s$, have maximum $t$ by \eqref{Gt}. The latest shell gives $\max\{Q+B(s),Q+A(s)+G(t)\}$. Thus
\begin{align}
 \mathcal P(y)&\le\max\{V_1(s,t,y),V_0(s,t,y)\},\label{two}\\
 V_1&=(1-r)(Q+A(s)-sy)+r(Q+A(t)-ty),\notag\\
 V_0&=(1-r)(Q+B(s)-sy)+rt(1-y).\notag
\end{align}

\begin{prop}\label{relaxed}
For $A'(c)\le y\le .75$ choose $c\le s\le1.95$ and $1.54\le t\le c$ by
\begin{equation}\label{mix}
 \begin{gathered}
 G(t)=e(s),\quad a=A'(s),\quad v=B'(s),\quad z_1=A'(t),\\
 \alpha=\frac{a-z_1}{1-v+a-z_1},\qquad
 y=(1-\alpha)a+\alpha v.
 \end{gathered}
\end{equation}
Such a choice exists and $\mathcal P(y)=V_1=V_0$ there. For $y\in K$ the relaxed values $\mathcal P(y),\mathcal H(y)$ strictly exceed $QD_*(y),QH_*(y)$, respectively.
\end{prop}
\begin{proof}
The bounds $G(1.541)>e(1.95)>G(1.543)$ ensure a continuous choice of $t$ over the stated $s$-interval. At $c$ the mean is $A'(c)$. At $1.95$ it is greater than $.75$ by the derivative estimates in Section~\ref{numbers} applied to
$1-(1-v)(1-z_1)/(1-v+a-z_1)$, increasing in $a,v$ and nonincreasing in $z_1$ for $v\ge a$. This proves existence.

At index $-1$ use the ergodic law $\omega$ with slow Haar and mean $y$ from Section~\ref{restricted}. With probability $1-\alpha$ use the ordinary law at $s$ now and the ordinary law at $t$ at all earlier indices. With probability $\alpha$ use the pinned fast equilibrium at $s$ now and the origin earlier. Then $(1-\alpha)z_1+\alpha=y$, so every shell has the required mean. On the first path retain the signed differences in \eqref{Pdef}. Since $w_{i+1}/r=w_i$ and $d(\mu_{-1})=0$, the sum is exactly
\[
 (1-r)(f_s-d_s)+r(f_t-d_t)
   =(1-r)(Q+A(s)-sa)+r(Q+A(t)-tz_1)
\]
with subscripts indexing ordinary optimizers. On the second path retain only the latest reward. This gives $(1-r)(Q+B(s)-sv)$. Add the latest and earlier tilts on each path. The resulting values agree by $G(t)=e(s)$. Subtracting the weighted tilt costs \emph{in expectation} gives $V_1=V_0$ because each shell has mean $y$. Clipping can only increase the trial. This proves the assertion for the relaxation.

For $y\in K$ we have $t\le c$ below the ordinary minimizing tilt. Thus the second term in the convex combination defining $V_1$ uses a strictly suboptimal tilt for $QD_*$. The same strictness for $\mathcal H$ follows because the minimizing tilt for $QH_*$ exceeds $c_H$. The random origin windows in the relaxation have not been constructed on a single input.
\end{proof}

\section{Counting at one positive deadline}\label{single}
The same code gives a localized pressure calculation. In this section the graph is the diagonal. For $0\le\alpha\le1$ let $m=\lfloor r\alpha n\rfloor$ and
\[
 Z_n(s,\alpha)=\int_{\|x\|_\T\le3^{-m}}\exp(s S_n g(x,x))\,\dd x .
\]
We claim
\begin{align}
 \lim_n n^{-1}\log Z_n(s,0)&=\max(A(s),W(s)) && (s\ge0),\label{fullZ}\\
 \lim_n n^{-1}\log Z_n(s,\alpha)&=(1-\alpha)A(s)+\alpha W(s)
 && (0\le s\le c).\label{localZ}
\end{align}

For the upper estimates take one allowed representative from each meeting depth-$n$ cell. The oscillation of $S_ng$ on such a cell is at most
$2\pi 3^{-n}\sum_{j<n}(2^j+3^j)<3\pi$.
Using a single code from Lemma~\ref{thresh} (including its literal option), the sum of the representative weights is bounded by the largest
$\exp(s S_ng+C_n)$ on these representatives, since the code has total mass at most one. Thus one may follow a single maximizing sequence, subtracting $Q$ per letter for cell length. Extract the shell limits, splitting at $r\alpha n$ for the early region if needed. No persistence is assumed. Apply the calculation of \eqref{four} with $x_0=e(s)/r$, charging $f$ alone on the latest shell. In fact if $\nu$ is the full prefix limit, the second term of \eqref{split} from $[0,rn)$ is $r\langle(x_0-d/r)_+\rangle_\nu$ by a change of variable. Add it back over the entire source prefix, so it also contributes on the latest shell. There is no charge for the part beyond $n$ since the latest threshold is zero. Adding $s z$ now accounts for the actual energy of each source interval. For $\alpha=0$ this proves the upper side of \eqref{fullZ}.

For $\alpha>0$ the source limit on $[0,m)$ is supported at the origin. Indeed both coordinates are uniformly near zero except for a bounded end at any fixed tolerance. The earlier-shell expression there is exactly $s$ since $f=0$ and $d=P$. On the rest of $[0,rn)$ the bound for $s\le c$ is $Q+B-x_0$. The latest fraction $1-r$ still gives $Q+B$. Subtracting $Q$ gives
\[
 (1-r)(Q+B)+r(1-\alpha)(Q+B-e/r)+r\alpha s-Q
 =(1-\alpha)A+\alpha W .
\]
One can first use finitely many shells and then discard their tail, or use the two thresholds directly on $[0,rn)$ and $[rn,n)$, since after the shift the second term is linear in the component population.

For the lower bound at $\alpha=0$ retain the product constant Fourier coefficient before restriction to the diagonal. All coefficients are nonnegative. For fixed $\alpha>0$ write $x=3^{-m}t$ on $[-1,1]$ in the rescaled variable, and insert the weight $(1-|t|)_+$. Through time $m$ freeze the fast coordinate at zero and through time $l=\lfloor\alpha n\rfloor$ freeze the slow coordinate at zero, using half-open time intervals. The total error in the exponent is $O_s(1)$ by geometric summation. The first $m$ terms give $sm$. On $[m,l)$ the integrand has the Fourier expansion of a pinned fast weight and on $[l,n)$ that of a product weight, each evaluated at linear functions of $t$. All coefficients are nonnegative and the triangular weight has nonnegative Fourier transform at every real frequency, with value one at zero. Keep the constant coefficient of each block separately. With the Jacobian this gives
\[
 \log Z_n(s,\alpha)\ge -mQ+sm+(l-m)B(s)+(n-l)A(s)-O_s(1).
\]
This proves \eqref{localZ}, and $\alpha=1$ provides the other lower branch of \eqref{fullZ}. In particular the positive cosine pressure has left derivative $A'(c)$ and right derivative $W'(c)$, distinct by the bounds below. This pressure comparison alone would give only an upper count inside the slope interval.

For $y\in K$ let $s<c$ approach $c$. We have $A'(c)<2/3$ and $W'(c)>.75$ by Section~\ref{numbers}. For each sufficiently close $s$ choose $\alpha$ with
$(1-\alpha)A'(s)+\alpha W'(s)=y$.
Hold this $\alpha$ fixed. The restriction in $x$ is then identical for $s,s+h,s-h$ at each $n$, with $0<h<\min(s,c-s)$. The probability proportional to the restricted integrand in $Z_n(s,\alpha)$ gives exponentially small mass to $|S_ng/n-y|>\delta$ for each $\delta>0$. Indeed for the upper tail the log bound per letter is
\[
 L_\alpha(s+h)-L_\alpha(s)-h(y+\delta)+o(1),
 \qquad L_\alpha=(1-\alpha)A+\alpha W ,
\]
strictly negative for sufficiently small fixed $h>0$ by \eqref{localZ}. Use $-h$ for the lower tail. Undo the tilt on the remaining set, giving ordinary length at least $\exp(n(L_\alpha(s)-s(y+\delta)-o(1)))$. Multiply by $3^n$ to bound the number of cells below. Let $\delta\downarrow0$ after $n\to\infty$, then $s\uparrow c$, using $A(c)=W(c)$. Conversely every counted cell lies within tolerance $\delta+3\pi/n$, so \eqref{fullZ} at $c$ gives the matching upper bound. This proves the formula for $\one$ in \eqref{deadline}. Moving the ordinary tilt to the right of $c$ also gives $D_*(y)<\one(y)$ on $K$.

\section{Finite certificates and unrestricted separation}\label{numbers}
We specify the computations by finite sums, rounding rules and rational comparison tests. Decimals in tests denote exact rationals. The aim is to certify inequalities without assuming an iteration has converged.

\subsection{Bounding weighted pressure with one slow coordinate}
Write $D(u)=\cos(2\pi u)$. Denote normalized integral pressures by $C(s,t)$ for $sg+tD$, by $C_0(b')$ for $b'D$ on doubling alone and by $J_2(s,v)$ for
\[
 s(g(u,v_1)+g(u,v_2))+vD(u)
\]
under one doubling and two triplings. They maximize respectively $a_s+t\lambda D-d$, $b'\lambda D-d$ and $2a_s+v\lambda D-d$ over slow laws by \eqref{defect} and the slow weight argument. Put $\theta=1/r-1$, $\epsilon=|t+\theta b'|$. Then
\begin{equation}\label{sand}
 \begin{aligned}
 L(s,t)&=(1+2\theta)C(s,t)-\theta J_2(s,2t-b')-\epsilon\le R(s),\\
 R(s)&\le C(s,t)+\theta C_0(b')+\epsilon=U(s,t).
 \end{aligned}
\end{equation}
For the upper bound add the two inequalities at a common slow law. For the lower take the maximizing projection for $C$, where
$J_2(s,2t-b')\ge2C(s,t)+d-b'\lambda D$.
It follows that $a_s(\lambda)-d/r\ge L(s,t)$. In particular its \emph{joint} equilibrium satisfies
\begin{equation}\label{trial}
 z=\partial_s C(s,t),\qquad f-d/r\ge Q+L(s,t)-sz .
\end{equation}
This last estimate will give fixed-mean lower bounds.

\subsection{A rational pressure computation}\label{calc}
Here are full instructions to reproduce the enclosures below. The index $j=-1,0,1,2$ refers respectively to $B(s),C_0(t),C(s,t),J_2(s,t)$. Use $A(s)=C(s,0)$. The coordinate bases are $(3)$ for $-1$ and $(2,3,\ldots,3)$ with $j$ fast coordinates otherwise. For each character of frequency vector $a$ and field $x$, form the Laurent polynomial
\[
 T_N(x,a)=\sum_{i=0}^N\frac{(x/2)^i}{i!}
               \sum_{l=0}^i \binom{i}{l} X^{(2l-i)a}.
\]
Use $N=30$ for every fast or mixed character, $N=16$ for the pure slow character. Multiply the factors for the desired potential to give $T$. Mixed characters have a one in the slow and the corresponding fast place, zeros elsewhere. The pinned character is the single unit vector. Define $\mathcal L f$ by multiplying $f$ by $T$, dropping monomials whose indices are not coordinatewise divisible by the bases and dividing surviving indices by those bases. This is the normalized inverse-branch average. The product may be processed one fast character at a time, dividing its fast index immediately, and the slow index last.

For clarity the following recurrence uses rational coefficients throughout. Set $G_0=10^{21}$ and start with the constant polynomial $f=G_0$. Repeat exactly 40 times
\[
 g=\mathcal L f,\qquad
 f_k\ \leftarrow\
 \begin{cases}
 \lfloor G_0 g_k/g_0\rfloor&\text{if }G_0|g_k|\ge g_0,\\
 0&\text{otherwise}.
 \end{cases}
\]
Subscripts denote coefficients, updated simultaneously. For an integer implementation multiply each $T_N$ by $N!(2\,\mathrm{den}(x))^N$ and divide the final image by the product of these denominators. Compute one more image $g=\mathcal L f$ \emph{without rounding}. Set
\[
 \rho=g_0/G_0,\qquad
 \delta_{\rm res}=\frac{10}{G_0}\sum_k |g_k-\rho f_k|.
\]
In the following calculations the checks are $f_0=G_0$, $\sum|f_k|<1.9G_0$ and the residual tests below. Negation symmetry makes $f$ real, so $f>G_0/10$. Thus $|g/f-\rho|\le \delta_{\rm res}$. For each factor the relative Taylor error is bounded by
$e^{2|x|}|x|^{N+1}/(N+1)!<10^{-14}$, using $|s|\le2.8$, $|t|\le .334$ and $e^6<1000$. Hence the polynomial weights are positive and the log pressure error from all factors is below $10^{-12}$. Iterating pointwise bounds on $\mathcal L f/f$, comparing $f$ with constants and integrating proves the claim, because the integral of the iterated transfer of one is the corresponding product integral.

Use $E_j(x)=\sum_{i=0}^j x^i/i!$ and $\widehat E_j(x)=E_j(x)+2x^{j+1}/(j+1)!$. For $0\le x\le6$ these bracket $e^x$ at $j=45$. Use lower endpoints
\[
 P_-=.693147180559945,\qquad Q_-=1.098612288668109
\]
with width $10^{-15}$ by the same test. To enclose each pressure take
$l=(k-2)10^{-11},\ u=(k+2)10^{-11}$, where $k$ is the nearest integer to $10^{11}\log\rho$. Equivalently find $k$ by bisection using the exponential sums. Check
\begin{equation}\label{resid}
 \widehat E_{45}(l+10^{-12})<\rho-\delta_{\rm res},\qquad
 \rho+\delta_{\rm res}<E_{45}(u-10^{-12}).
\end{equation}
Only these rational tests matter for the endpoints. As cross-checks the following upper bounds suffice over all the calls below.
\[
\begin{array}{c|cc}
 j&\sum|f_k|/G_0&\delta_{\rm res}\\\midrule
 -1&1.36&2.5\cdot10^{-19}\\
 0 &1.01&6.0\cdot10^{-20}\\
 1 &1.05&2.0\cdot10^{-16}\\
 2 &1.43&7.2\cdot10^{-12}
\end{array}
\]
All subsequent arithmetic can use outward interval operations. Write $r_-=P_-/Q_+$, $r_+=P_+/Q_-$ and $\theta_-=1/r_+-1$, $\theta_+=1/r_--1$. In \eqref{sand} use $b'$ nearest to $-t/\theta_-$ at nine decimal places. At the fields used the maximum of $|t+\theta_\pm b'|$ is below $10^{-9}$, which we use for $\epsilon$. For any pressure $D$ with other fields held fixed, derivative bounds $D'_-,D'_+$ at $s$ mean
\begin{equation}\label{sec}
 \frac{D_-(s)-D_+(s-h)}h,\qquad
 \frac{D_+(s+h)-D_-(s)}h,\qquad h=.0001.
\end{equation}

\subsection{Comparison tables}
We give the inputs and the remaining comparisons so that no external data tables are needed. For $c_-=1.623866$, $c_+=1.623867$ the tests give
\[
 W(c_-)<A(c_-),\quad W(c_+)>A(c_+),\quad
 .62530<A'(c)<.62533,\quad .77528<B'(c)<.77533,
\]
using \eqref{sec} at the left and right endpoints for the derivative bounds. For $a=1.758$, $b_1=1.7584$, $t=-.032272$,
\[
 Q+L(a,t)>a,\qquad Q+U(b_1,t)<b_1 .
\]
Thus $a<c_H<b_1$. At $(x,t',k)=(1.723,-.0306,.644)$ and $(1.793,-.034,.659)$ one has
$Q+U(x,t')<a+k(x-a)$.
Replacing $a$ by $c_H$ increases the right side. The two secants give $.644<R'(c_H)<.659$.

For the weighted column of Table~\ref{tab:main} use the following pairs of probes $x=s\pm.002$. The last two columns bound $\partial_s C(x,t)$ by \eqref{sec}, at the minus and plus probes respectively.
\[
\begin{array}{c|rrcc}
 y&s&t&x=s-.002&x=s+.002\\ \midrule
 2/3&1.83889&-.036209&(.66628,.66631)&(.66702,.66705)\\
 .70&2.0385&-.046557&(.69967,.69970)&(.70030,.70033)\\
 .75&2.4258&-.068084&(.74976,.74978)&(.75021,.75024)
\end{array}
\]
For example, at $t=-.046557$ the integers $k$ for $x=2.0404,2.0405,2.0406$ are $84969895963$, $84976899003$, $84983902200$. Including both endpoint errors in \eqref{sec} gives $[.7003036,.7003201]$ at the middle point.

At each probe let $e_x$ be the larger endpoint distance from $y$ in its derivative interval. With $l_H,u_H$ the corresponding printed $H_*$ endpoints, the tests are
\[
 Q+L(x,t)-xy-.002 e_x> Q l_H,\qquad
 Q+U(x,t)-xy<Q u_H .
\]
Indeed \eqref{trial} bounds $f-d/r+s(z-y)$ below by the first left side. Mixing the two actual laws to mean $y$ cancels $s(z-y)$. The upper test follows from \eqref{variat}. This use of two laws avoids inferring a lower bound for an infimum from a single pressure evaluation.

For $D_*$ use the following tilted intervals and target enclosures.
\[
\begin{array}{c|rrcc}
 y&l&u&l_D&u_D\\ \midrule
 2/3&1.8237&1.8239&.5338377&.5338379\\
 .669&1.8360&1.8362&.5299511&.5299512\\
 .671&1.8467&1.8469&.5265988&.5265990\\
 .70&2.0127&2.0130&.4757077&.4757078\\
 .75&2.3655&2.3659&.3764506&.3764507
\end{array}
\]
In each row $A'_+(l)<y<A'_-(u)$ and convexity gives the tests
\[
 Ql_D<Q+A(l)-ly-(u-l)(y-A'_-(l))
 \le QD_*(y)\le Q+A(l)-ly<Qu_D.
\]
The bounds $1.70\le s\le2.366$ for the ordinary supports on $K$ follow. For weighted supports the lower bound follows from $R'(c_H)<2/3$. At the upper end
$Q+L(2.8,-.09)-2.8\cdot .75>.37315 Q$,
while the probe $2.4278$ gives a strictly smaller objective. Convexity and ordering of minimizing tilts give $s\le2.8$ throughout $K$.

For \eqref{.78} and \eqref{capineq} the same computation gives
$B(1.60)<.6403$, $B(1.70)<.718570$. Evaluate $f_B(.78)$ at $1.60$. For the other side $A(s)\ge\log I_0(s)$ by keeping individual constant terms. We verify $\sup_{s\ge0}(.78s-\log I_0(s))<.7603$. Put
\[
 T(x)=\sum_{j=0}^{20}\frac{(x/2)^{2j}}{(j!)^2},\quad
 l=2.64613,\quad u=2.64614,\quad t=.78u-.7603.
\]
The floors after multiplication by $10^9$ of
$.78T(l)-T'(l)$, $T'(u)-.78T(u)$ and $T(l)-\widehat E_{20}(t)$
are $1193,2372,205859$ respectively. The two series tails for $I_0,I_0'$ at these points are below $10^{-30}$ by comparison from term 21. The derivative signs bracket the maximizer by strict convexity of $\log I_0$ (positive tilted variance), and the third comparison proves the claim. This gives $D_*(.78)\ge1-.7603/Q>.3079$.

For \eqref{Gt} and \eqref{mix} the differences
\[
 G(1.541)-e(1.95),\qquad e(1.95)-G(1.543),\qquad
 (1.54/2.5)e(2.5)-G(1.54)
\]
exceed $.00066,.00067,.00768$, respectively. For $a=A'_-(1.95)$, $v=B'_-(1.95)$ and $z_1=A'_+(1.543)$, the tests give $a>z_1$ and
$1-(1-v)(1-z_1)/(1-v+a-z_1)>.75$.

Finally the following use of \eqref{two} needs no numerical root solving. The last three columns bound $b_1(1-y)/Q$ above, $\max(V_0,V_1)/Q$ above and $(Q+A(c_-)-c_+ y)/Q$ below, strictly.
\[
\begin{array}{c|rrccc}
 y&s&t&\text{Hausdorff}&\text{packing}&\text{one deadline}\\ \midrule
 2/3&1.724331&1.599692&.533522&.537085&.53749\\
 .70&1.805520&1.5793585&.480170&.486892&.48822\\
 .75&1.931604&1.546810&.400142&.410626&.41432
\end{array}
\]
For the first $(s,t)$ alone the rational comparison
\[
 \max(V_0(s,t,z),V_1(s,t,z))+.000413 Q
     <Q+A(c_-)-c_+z
\]
holds at $z=2/3,.75$. Each branch is affine in $z$. This proves the uniform loss in \eqref{deadline}.

\subsection{From endpoint estimates to a gap}
At $2/3,.669,.671$ use the lower secant expressions for $QD_*$ before rounding to the printed $l_D$. They give
\[
 QD_*(y)-1.7584(1-y)>.0003474,\quad .000180,\quad .000014
\]
respectively. By concavity and \eqref{Hcap}, $Q(\PP E_y-\HH E_y)$ exceeds $.000180$ on $[2/3,.669]$ and $.000014$ on $[2/3,.671]$. Up to $y_0=R'(c_H)$ use exact Hausdorff dimension, \eqref{strict} and the packing construction for every $y>0$. At $y_0$, $QD_*(y_0)>c_H(1-y_0)$. Concavity of $QD_*(y)-c_H(1-y)$ from $y_0$ to $.671$ fills the interval. Reflection of the laws proves \eqref{sep}. Together with product Haar at zero this completes Theorem~\ref{mainfree}.

\section{Recovering digits before an aligned pair of words}\label{arith}
The packing relaxation permits long pieces close to the origin at two matched resolutions. We describe a constraint lost in the passage to populations. This section concerns the diagonal. Write $l(a)=\lfloor a/r\rfloor$ and $\lambda_a=2^{l(a)}3^{-a}\in(1/2,1]$. For $0<\xi<1$, call a start $a$ resonant at length $m$ if
\begin{equation}\label{res}
 \|q\lambda_a\|_\T\le4\cdot 3^{-m}
 \quad\text{for some integer }1\le q\le3^{\lfloor\xi m\rfloor}.
\end{equation}

\begin{theorem}[Comparable windows]\label{resonance}
For fixed $L>0$, the number of $m$-separated resonant starts of common length $m$ in any interval of length $Lm$ is bounded by a constant depending only on $\xi$, for sufficiently large $m$ depending on $\xi,L$. In particular, take disjoint intervals $[a-k,a+m)\subset[0,N)$, with $0\le k\le\xi m$. Suppose $m$ lies in a bounded number of ranges $[M,AM]$, with $A$ fixed, $M\to\infty$, $M=o(N)$ in each range. The total enlarged length of the resonant members is $o(N)$.
\end{theorem}
\begin{proof}
We use Schlickewei's subspace theorem \cite[pp.~245--246]{Sch} in the integer form of \cite[Theorem 2.3]{Bilu}. Fix $D$ independent rational linear forms $L_{v,i}$ in $D$ variables at each $v\in\{\infty,2,3\}$, with $|p|_p=1/p$. For each fixed $\delta>0$ the nonzero integer vectors satisfying
\[
 \prod_{v\in\{\infty,2,3\}}\prod_{i=1}^D |L_{v,i}(Z)|_v
       \le \|Z\|_\infty^{-\delta}
\]
lie in finitely many proper rational subspaces. No primitivity hypothesis is needed.

Choose witnesses $p_i,q_i$ with $|q_i\lambda_{a_i}-p_i|\le4\cdot3^{-m}$. For large $m$ both are positive. Bin denominators as $3^{um}\le q_i\le3^{(u+\eta)m}$ with finitely many $0\le u\le\xi$. For a fixed even $n$, if there are sufficiently many starts in a bin, select $n$ such that for any two distinct subsets of the same size, the sums of their starts differ by more than $10nm$. To adjoin a start, comparisons containing it on both sides reduce to previous comparisons. Each remaining new comparison excludes an interval of length $20nm$, and at most $4^n$ pairs need be considered at a step. The spacing assumption bounds the exclusions independently of $L$.

Sort the selected starts, set $d_i=a_i-a_1$, $l_i=l(a_i)-l(a_1)$ and
\[
 A_i=3^{d_i}p_i,\qquad B_i=2^{l_i}q_i,\qquad x_i=A_i/B_i .
\]
Since $2^{l_i}\asymp3^{d_i}$, we have
\[
 |x_i-\lambda_{a_1}|\ll3^{-(1+u)m},\qquad
 |A_i|,|B_i|\ll3^{d_i+(u+\eta)m}.
\]
Take $j=n/2$, $D=\binom nj$ and form the integer vector
\[
 Z_S=\prod_{i\in S} A_i\prod_{i\notin S} B_i,\qquad |S|=j.
\]
At both finite places use coordinate forms. Their combined product is at most $O_n(3^{-D\sum_i d_i})$ since each index contributes a factor $3^{d_i}$ or $2^{l_i}$ in every coordinate.

At infinity take $w=\lfloor(1/2-\epsilon)n\rfloor$ and $R_0=\sum_{t<w}\binom nt$. For fixed $\epsilon>0$, $R_0/D\to0$ by the exponential binomial tail bound and $D\ge2^n/(n+1)$. Choose $D-R_0$ independent rational row vectors annihilating all rows $(\ii_{\{E\subseteq S\}})_S$ for $|E|<w$. Complete them to a rational basis. After factoring $\prod_i B_i$ from the coordinates, expand $\prod_{i\in S}x_i$ around the common number $\lambda_{a_1}$. The coefficients at every error monomial of degree below $w$ cancel in the first forms since $|S|$ is fixed. Thus each such form saves a factor $3^{-w(1+u)m}$ over the bound $O_n(3^{\sum_i d_i+n(u+\eta)m})$. All forms are fixed independently of the unknown common number. The product over the three places is at most
\[
 O_n(1)\,3^{Dm\{n(u+\eta)-(1-R_0/D)w(1+u)\}} .
\]
Choose $\epsilon,\eta>0$ small and then $n$ large so the braces are uniformly negative for $0\le u\le\xi$, possible since $\xi/(1+\xi)<1/2$. These choices are independent of $L$. For fixed $L$, $\log_3\|Z\|_\infty\le n(L+\xi+\eta)m+O_n(1)$, giving a fixed negative power as required.

No fixed nonzero integral relation among these coordinates can hold for large $m$. Indeed $v_3(Z_S)=\sum_{i\in S}d_i+e_S$ with $0\le e_S\le n\xi m+O_n(1)$ by the original witness bounds. Equal-cardinality separation forces gaps tending to infinity, even after adding the valuations of fixed nonzero coefficients. The unique minimum valuation excludes cancellation. This contradicts the finite collection of subspaces, proving the first assertion uniformly in absolute location.

For common $m$ divide the horizon into spans of length $Lm$. The total enlarged length divided by $N$ is at most $C_\xi(1+\xi)(1/L+m/N)$ for all sufficiently large $m$ at fixed $L$. Take $N\to\infty$ with $m\to\infty$, $m=o(N)$, then $L\to\infty$. For each range split into finitely many multiplicative bins of ratio $1+\delta$ with $\xi(1+\delta)<1$. Use the lower length in each bin, enlarging $\xi$ slightly beyond $\xi(1+\delta)$ to absorb rounding. The starts are separated by at least this lower length, and each enlarged interval has length bounded by a fixed multiple of it. This proves the total length estimate.
\end{proof}

\paragraph{Recovery.}
Given the ternary prefix through depth $a-k$, write $x=3^{-a}(3^k j+i+v)$ with $j$ known, $0\le i<3^k$, $0\le v<1$. Specify the ternary word on $[a,a+m)$ and the binary word on $[l(a),l(a+m))$. Then $\lambda_a i$ modulo one lies in an arc of length at most
$2^{l(a)-l(a+m)}+\lambda_a3^{-m}\le3\cdot3^{-m}$.
Off \eqref{res} the integer $i$ is unique by subtraction. Thus lists of sizes $U_0,V_0$ determined from the known prefix allow at most $U_0V_0$ continuations through $a+m$, including the preceding $k$ digits.

For example, alternate $m$ free ternary digits with $m$ prescribed ternary digits and prescribe also the binary word matched to the latter interval. The prescriptions may depend on the prefix at the beginning of each free interval. If $m\to\infty$, $m=o(N)$, there are at most $3^{o(N)}$ depth-$N$ names. For fixed $\xi<1$ send the first $m-\lfloor\xi m\rfloor$ free digits and recover the rest, sending resonant pairs and incomplete ends literally. Then let $\xi\uparrow1$.

\subsection{A restricted class allowing high components}\label{marked}
Here is a quantitative use of the arithmetic bound. Fix $y\in K$. Require that for every sequence of deadlines $N\to\infty$ a subsequence permits disjoint pairs
\[
 I_-=[a-k,a),\qquad I_+=[a,a+m)
\]
as in Theorem~\ref{resonance}, with $2^{a+m}3^{-a+k}<1$ on the pairs. The constants $\xi<1$, $A$ and the bound on the number of length ranges are fixed along that subsequence. Allow also the empty family. Use the same labels $-,+$ for the unions, and $0$ for the complement in $[0,N)$. More generally one may use $o(N)$ pairs with $k\le m$ if the freezing inequality holds and the pairs admitting a witness to \eqref{res} with $1\le q\le3^k$ have total length $o(N)$.

Take simultaneous limits $\rho_j,\sigma_j$ as in \eqref{meas} on these regions, with masses $p_j$, $j=-,+,0$. Require the following conditions almost surely in the indicated decompositions.
\begin{itemize}
\item On $\rho_0$ the source mean is at most $.81$.
\item On $\rho_+,\sigma_+$ both deficits $b$ are at least $.247$, and
$\langle F\rangle_{\rho_+}+\langle1-b\rangle_{\sigma_+}\le .015p_+$.
\item On $\rho_-$ the mean is at most $y$. Under $\rho_-,\sigma_-$ the distributions of $b$ coincide and are supported on $[0,.10]$. Also $p_-\ge .80p_+$.
\end{itemize}
The resulting class inside $E_y$ has both dimensions given by \eqref{stars}.

Indeed the unmarked part uses \eqref{split} at $Qm_0$. The other two parts together cost, in dimension units, at most
$\langle F\rangle_{\rho_+}+\langle1-b\rangle_{\sigma_+}$.
To see this send endpoints and flags for $o(N)$ pairs, and send the negligible exceptional pairs literally. On the others the prefix before $I_-$ leaves at most two choices of the current slow word on $I_+$ by the freezing inequality. Specify this choice and send the two words on $I_+$ and its matched interval using the ordinary conditional fast and slow type lists in Lemma~\ref{thresh}, sending full list indices. Recovery gives $I_-$ for free. For fixed $k'$-word tests and $h$-blocks the incomplete ends cost $O(h)$ per pair. Averaging residues gives the sliding type estimates, then $N\to\infty$, $h\to\infty$ and $k'\to\infty$ give the stated costs. This option can be included in the same mixture code.

Compare with the allowance
\[
 A_j=\langle\ell(z)+\beta u\rangle_{\rho_j}-\langle u\rangle_{\sigma_j},
 \qquad u=\min(b,m_0)
\]
from \eqref{capineq} at $.81$. It covers the unmarked part. On the other parts
\[
 A_+\ge p_+\{v-.25s_{\max}/Q-(1-\beta)m_0\},\qquad
 A_-\ge p_-(v-d_0)
\]
where $d_0=0,.037$ for $\beta=1,r$ respectively. The second bound uses $(1-r).10<.037$. The values in Section~\ref{restricted} give
\[
 v-.25s_{\max}/Q-(1-\beta)m_0+.80(v-d_0)>.017 .
\]
This covers the $.015$ cost. The sum of allowances depends only on the full prefix and its dilation. For packing, apply the first identity of \eqref{cancel} after extraction along any candidate violating sequence. For Hausdorff first extract the full shell limits before choosing any marks, choose a shifted deadline sequence by the second identity, and only then extract the marks. The full limits at that shift are unchanged. This proves the upper bounds. Empty marks include the lower constructions of Theorem~\ref{maincap}.

The proof of Theorem~\ref{resonance} fixes the span ratio before the length tends to infinity. It yields no summable error over unboundedly many length ranges. In particular the unrestricted spectra on $K$ would require further control of alignments, including partial coincidences which need not have the preceding regions used here.

\section{An exact optimization retaining all deadlines}\label{tree}
For completeness we give a characterization on the diagonal valid for all $y$, including where the population bounds do not agree. Its inner problems are finite. No rate of approximation by a finite horizon is asserted.

Fix a strictly increasing sequence of positive integers $n_j$ and $0\le d\le1$. For a ternary word $w$ of length $n$ let $x_w$ be its left endpoint and $c_w=3^{-dn}$. At depths $n_j\le n<n_{j+1}$ allow $w$ if
\begin{equation}\label{test}
 |S_n g(x_w,x_w)-ny|\le n/j+3\pi.
\end{equation}
Earlier depths are free. Test bands $1,\ldots,J$, ending at depth $n_{J+1}-1$. Forbidden vertices have zero values in all states. Truncate all sums of masses at one.

For Hausdorff dimension set the terminal allowed value to $c_w$, and at all earlier allowed vertices use $\min(c_w,\sum_i H_{wi})$, with $i$ a ternary digit. For packing use $U_w,V_w$ when the current band is already satisfied or still needs a hit, respectively. At the terminal allowed level set $U_w=1$, $V_w=c_w$. At the last depth of any earlier band use
\begin{equation}\label{reset}
 U_w=\sum_i V_{wi},\qquad V_w=\min(c_w,U_w).
\end{equation}
At the other allowed depths in a band use
\[
 U_w=\sum_i U_{wi},\qquad
 V_w=\max\left\{\min(c_w,U_w),\ \sum_i V_{wi}\right\}.
\]
Before the first band sum the waiting values. Write $V_X(d,(n_j),J)$ for the resulting root mass for $X={\rm H},{\rm P}$.

\begin{theorem}\label{paths}
For either dimension,
\[
 \dim_X E_y=\sup\big(\{0\}\cup
 \{d\in[0,1]:\text{some }(n_j)\text{ satisfies }
                       \inf_{J\ge1}V_X(d,(n_j),J)>0\}\big).
\]
\end{theorem}
\begin{proof}
Work in the ternary sequence space, whose projection preserves both set dimensions by the comparable mesh counts. At finite horizons the recursion computes the largest root mass at most one in a consistent flow supported on allowed paths. For Hausdorff each vertex must respect its cap. For packing each used path must meet a mass at most the cap once in each band. Smaller incoming masses are attainable by scaling. A waiting vertex can hit now or leave a hit to every used child. At the last depth of a band it must hit now, explaining \eqref{reset}. For example, with two single-depth bands at depths one and two, one surviving parent and all three of its children, the root capacity is $3^{-d}$ for $0\le d\le1$. The cap in the first band binds even if all children can meet their own caps.

Positive infimum for one schedule gives a nonzero limiting flow by compactness. Any path of occupied prefixes violating the packing condition in a completed band would give finitely many strict inequalities persisting at finite horizons. Zero-mass prefixes are null. By the oscillation estimate in Section~\ref{single}, the limit probability after normalization is concentrated on $E_y$. The Hausdorff mass bound gives dimension at least $d$. For packing, a set of upper box dimension less than $d$ has summably small total mass in its cells of mass $\le C3^{-nd}$, summed over all $n$, for each fixed $C$. Almost every path has infinitely many such hits with the normalization constant, so each such set is null. This proves the lower direction.

For the converse fix $0<d<\dim_X E_y$. Apply Feng and Huang \cite[Theorems 1.2--1.3 and Example 1.4]{FH} to the preimage of $E_y$ in the finite full shift. It is Borel by the convergence test, the shift has finite entropy, and replacing the prefix metric $e^{-n}$ by $3^{-n}$ divides dimensions by $Q$. A Bowen ball at any fixed small radius is a cylinder of length $n+O(1)$. Thus there is a probability $\mu$ concentrated on the preimage for which the integral of
\[
 \liminf_n\frac{-\log\mu[w_n]}{nQ}
 \quad\text{or respectively}\quad
 \limsup_n\frac{-\log\mu[w_n]}{nQ}
\]
exceeds $d$, where $w_n$ is the path's prefix. In particular the indicated rate exceeds $d$ on a set of positive mass. By uniform convergence on a smaller set and inner regularity, take a compact subset $K_0$ of positive mass there with uniform convergence of the scalar averages. In the Hausdorff case also require $\mu[w_n]\le c_{w_n}$ from a common depth onward, possible by countable exhaustion. Choose the schedule late enough for \eqref{test} in every band by the oscillation bound. Restrict $\mu$ to $K_0$ without renormalizing. For Hausdorff, a further fixed scaling enforces the finitely many earlier caps.

For packing every path of $K_0$ has arbitrarily late hits $\mu[w_n]\le c_{w_n}$. After choosing $n_j$ these hit cylinders at depths $n\ge n_j$ cover $K_0$. A finite subcover permits taking $n_{j+1}$ strictly beyond all selected depths and sufficiently late for the next tolerance. Restriction only decreases masses, and every occupied finite path extends into $K_0$. Thus one schedule works through every horizon with root mass at least $\mu(K_0)$ in the packing case. This proves the converse.
\end{proof}

The schedule must work for all horizons. If schedules were chosen separately for each horizon, no single tree of tested prefixes would follow by the fixed-schedule compactness argument. This formula preserves the positions of the words but leaves an infinite optimization. At $.70$, for instance, the difference between the two invariant values is certified, whereas the possibility of an unrestricted dimensional excess due to changes of components across scales remains open here.

\paragraph{AI disclosure.}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems,
substantially developed performant research and validation methods, and
oversaw the work. Astra 6.3 and generative AI assisted with mathematical
derivations, literature analysis, critique, and manuscript preparation. The
results are presented with written proofs. No human proof verification or
formalization is claimed.

\end{document}